\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[a4paper,textwidth=155mm,textheight=240mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{microtype,enumitem,xcolor}
\let\StartLefschetzBibliography\thebibliography
\renewcommand{\thebibliography}[1]{\StartLefschetzBibliography{#1}%
  \setlength{\rightskip}{0pt plus 1.2em}}
\definecolor{link}{HTML}{174C69}
\usepackage[unicode,pdfencoding=auto,psdextra,colorlinks,allcolors=link]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The Lefschetz standard conjecture for fibres of sums of maps from curves and surfaces},pdfauthor={}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}

\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\Z}{\mathbf Z}
\newcommand{\R}{\mathbf R}
\newcommand{\PP}{\mathbf P}
\newcommand{\A}{\mathbf A}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cX}{\mathcal X}

\newcommand{\BM}{\mathrm{BM}}

\newcommand{\pv}{{}^{\mathrm p}\!}

\newcommand{\chit}{\chi_{\rm top}}
\newcommand{\tG}{\widetilde G}

\newcommand{\tW}{\widetilde W}

\newcommand{\pt}{\mathrm{pt}}
\newcommand{\id}{\mathrm{id}}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Gr}{Gr}

\newcommand{\subhead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\pair}[1]{\langle #1\rangle}
\newcommand{\src}{\mathsf A}
\title[Lefschetz inverses for fibres of sums of maps]{The Lefschetz standard conjecture for fibres of sums of maps from curves and surfaces}
\author{Seung Ju Lee}
\date{}
\begin{document}
\begin{abstract}
For morphisms from products of smooth projective curves and surfaces to a complex abelian variety, we prove the Lefschetz standard conjecture for every smooth connected component of expected dimension in any scheme-theoretic fibre. For sums of maps from open curves and surfaces to a semi-abelian variety we construct projective extensions with the same property. Perverse sheaves of Euler characteristic zero yield correspondences from fibres over smaller quotients. For curve factors we compute the dimensions of these fibres and bound the orders of the cyclic isogenies. On products of projective hyperplanes minus their coordinate sections we treat a single multiplicative equation with all exponents nonzero and source dimension at least two. We prove the conjecture for the specified compactification at every nonzero parameter, blowing up the node when present. Outside the middle degree the cohomology is supplied by tensor powers of the first cohomology of one Fermat curve and Tate twists. Finally we reduce the general conjecture over $\mathbf C$ to generation by algebraic correspondences of quotients of graded costalks in hypersurface families.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

For a smooth projective complex variety $X$ of dimension $d$, let $L=L_h$ denote multiplication by the first Chern class $h$ of an ample line bundle. We use the inverse-power formulation of Grothendieck's Lefschetz standard conjecture $B(X)$ \cite[\S3]{GT}, equivalent to algebraicity of the lowering operator by \cite[Theorem~4-1, \textup{(3)}]{Kleiman}. It asks that the inverses
\begin{equation}\label{eq:B}
   (L^{d-k})^{-1}:H^{2d-k}(X,\Q)\longrightarrow H^k(X,\Q),
       \qquad 0\le k<d,
\end{equation}
be induced by rational algebraic cycles of codimension $k$ on $X\times X$. We write $B_k(X,h)$ for the assertion in one degree and $B(X)$ for all degrees and polarizations. Throughout, cohomology is Betti cohomology over $\Q$ unless another field is specified. Chow groups have rational coefficients. A simple perverse constituent will always mean a simple factor of the underlying perverse sheaf after extension to $\C$. All varieties are quasi-projective and opens are Zariski open unless specified otherwise. Smooth fibres and compactifications of pure dimension may be disconnected.

\subsection{Projective fibres}
Our first result concerns maps to an abelian variety. The dimension of the image enters the hypothesis.
\begin{main}\label{thm:A}
Let $Y_1,\dots,Y_n$ be smooth connected projective varieties of dimension at most two. Let $F:\prod_iY_i\to A$ be a morphism to a complex abelian variety, and let $Z$ be its reduced image. For any $g\in Z$ let $X$ be a smooth connected component of the scheme-theoretic fibre $F^{-1}(g)$. If $\dim X=\sum_i\dim Y_i-\dim Z$, then $B(X)$ holds.
\end{main}

Every such morphism is a translate of a sum of maps from the individual factors. Fix a base point $o$, set $a=F(o)$ and write $f_i(x_i)=F(o_1,\ldots,x_i,\ldots,o_n)-a$. The difference $F-a-\sum_i f_i$ vanishes on each factor through $o$. Its map on first homology is zero, so it lifts to the universal covering space $\operatorname{Lie}(A)$ and is constant by compactness. We use this sum description throughout.

We prove a more general result that includes multiplicative equations. A semi-abelian variety $G$ is an extension
\[
  1\longrightarrow T\longrightarrow G\longrightarrow A\longrightarrow 1
\]
of an abelian variety by a torus. We use multiplicative notation. Fix an identification $T\simeq\Gm^u$ and write $\bar G=G\times^T(\PP^1)^u$ for the associated projective compactification. It is a product of projective line bundles over $A$.

\begin{main}\label{thm:B}
Let $U_i$ be smooth connected quasi-projective varieties of dimension at most two, and let $f_i:U_i\to G$ be morphisms. Put
\[
 W=\prod_i U_i,\qquad F(x)=\prod_i f_i(x_i),\qquad
 Z=\overline{F(W)}\subset G,\qquad V_g=F^{-1}(g).
\]
There is a smooth projective compactification $M$ of $W$ with a morphism $\bar F:M\to\bar G$ extending $F$ such that its scheme-theoretic fibres $X_g=\bar F^{-1}(g)$ satisfy the following properties.
\begin{enumerate}
\item For general $g\in Z$, the fibre $X_g$ is a smooth projective compactification of $V_g$ with simple normal crossings boundary.
\item For any $g\in Z$, each smooth connected component of $X_g$ of dimension $\dim W-\dim Z$ satisfies $B$.
\end{enumerate}
One can take the model of Section~\ref{sec:compact}, obtained from projective completions of the individual maps by blowing up intersections of boundary divisors.
\end{main}

A general parameter means every point in a nonempty Zariski open subset. Part~\textup{(ii)} includes all the fibres in~\textup{(i)} after restriction to such an open. Theorem~\ref{thm:A} follows since the construction for projective factors and an abelian target leaves the product unchanged. The argument applies over singular points of the image by passing to the Stein factorization in Lemma~\ref{lem:norm}.

The conclusions of both theorems extend to finite products of the indicated smooth projective fibres. In particular their K\"unneth projectors are algebraic, numerical and homological equivalence agree on rational algebraic cycles, and the Hodge standard conjecture holds for their algebraic classes. We recall the implications in Section~\ref{sec:cycles}.

\subsection{Quotient fibres and cyclic covers}
The proof uses generic vanishing on $G$. A simple perverse sheaf of Euler characteristic zero is pulled back from a quotient $G/S$, up to a character and a shift, with $\dim S>0$. We show how to obtain spanning maps on the cohomology of a fibre from such a description. After a finite cover the maps are restrictions followed by traces. Along the boundary a different quotient occurs, given by the image of a torus of normal directions. Both quotients permit induction on $\dim G$.

For a dominant product of $r$ nonconstant curve maps, let $s=\dim G$ and $d=r-s$. Below the middle degree, $W_kH^k(V_g)$ for general $g$ is spanned using subsets $I\subseteq\{1,\ldots,r\}$. Let $S_I$ be the connected subgroup generated by the differences of the maps with indices in $I$. The sources are products of the completed curves in $I$ with compactified fibres of the remaining maps over $G/S_I$, after cyclic covers on the remaining factors chosen for each constituent. For each summand needed in degree $0\le k<d$ one can choose $I$ and a degree $0\le a\le k$ from the completed curves in $I$ so that the dimension $e$ of the remaining fibre satisfies
\begin{equation}\label{eq:boundintro}
         e=d-|I|+\dim S_I=k-a,\qquad
        W_aH^a\Bigl(\prod_{i\in I} U_i\Bigr)\ne0 .
\end{equation}
In particular $e=k$ for punctured rational curves. Section~\ref{sec:rank} also gives the order bound and examples attaining it.

\subsection{Special fibres and the general conjecture}
Write $P=\PP^1\setminus\{0,1,\infty\}$. The equations
\begin{equation}\label{eq:product}
           \prod_{i=1}^r x_i^{A_i}(1-x_i)^{B_i}=t,
       \qquad x_i\in P,\quad A_i,B_i\in\Z^s,\quad t\in\Gm^s
\end{equation}
are a special case of Theorem~\ref{thm:B}. Here a vector of exponents defines a cocharacter. Smoothness of the open fibre alone permits singularities at infinity. We therefore study the lowest weight on the open part of an arbitrary fibre where the differential of the map is surjective. After removing constant factors there is one further possible contribution on this locus, from a simple perverse sheaf of Euler characteristic one. We characterize the case of point support and construct cycles from a graph on the punctures in Sections~\ref{sec:circuit} and~\ref{sec:graphs}.

For $n\ge2$ put
\[
  \mathbb T_n=\Gm^n/\Gm,\qquad
  Q_n=\{[z_1:\cdots:z_n]\in\mathbb T_n:\ \textstyle\sum z_i=0\},
\]
with the diagonal quotient, so that $Q_3\simeq P$. We consider a single equation on a product $W=\prod_{i=1}^b Q_{n_i}$ with $n_i\ge3$. Let
\begin{equation}\label{eq:scalarintro}
 F(z)=\prod_{i,j}z_{ij}^{v_{ij}},\qquad
 v_{ij}\in\Z\setminus\{0\},\qquad\sum_jv_{ij}=0\quad\text{for each }i .
\end{equation}
Take $r=\dim W\ge2$, $d=r-1$ and $x_\star=([v_{i1}:\cdots:v_{in_i}])_i$. Compactify each factor by its projective hyperplane and resolve the map to $\PP^1$ by the boundary blow-ups of Lemma~\ref{lem:blow}.

\begin{main}\label{thm:scalar}
The only critical point over $\Gm$ is $x_\star$, and it is nondegenerate. Let $X_t$ be the resulting projective fibre at $t\in\Gm$, with its node blown up if $t=F(x_\star)$. Then $X_t$ is smooth and satisfies $B(X_t)$. Put
\[
 D=\operatorname{lcm}_{a>0,\ b'<0}\gcd(a,|b'|),
    \qquad C_D=\{u^D+v^D+w^D=0\}\subset\PP^2 ,
\]
where $a,b'$ range over entries of the list of all $v_{ij}$. For $k\ne d$, $H^k(X_t)$ is a direct summand by algebraic correspondences of a finite direct sum of
\[
             H^1(C_D)^{\otimes j}(-a'),\qquad j+2a'=k,\quad j,a'\ge0 .
\]
If the entire list can be paired into opposites, the Chow motive of $X_t$ is a finite direct sum of Tate motives.
\end{main}

\subsection{A costalk criterion for hypersurface families}
Fix $d\ge2$, $m\ge2$, and let $u_1,\dots,u_N$ list the exponents of all monomials of degree at most $m$ in $d+1$ variables. Form the quotient $T$ of $\mathbb T_N$ by the subtorus $x\mapsto[x^{u_1}:\cdots:x^{u_N}]$. Let $F:Q_N\to T$ be the induced morphism, $r=N-2$, and $s=\dim T=r-d$. Write
\[
 \cP=\Gr_r^W\pv H^0 RF_*\Q_{Q_N}[r].
\]
Here $\pv H^j$ denotes perverse cohomology, and weights are those of mixed Hodge modules. In $\Gr^W_a H^b(-)(s)$ we take the graded piece before the Tate twist.

\begin{main}\label{thm:C}
The perverse sheaf $\cP$ is simple over $\C$ and has Euler characteristic one. Let $i_t:\{t\}\hookrightarrow T$. For every $t$ and every open $V$ of the submersive locus of $F^{-1}(t)$, there is a surjection of Hodge structures
\begin{equation}\label{eq:singleintro}
    \Gr^W_{r+\ell} H^\ell(i_t^!\cP)(s)\longrightarrow W_kH^k(V),
       \qquad \ell=s+k-d,\qquad 0<k<d.
\end{equation}
The Lefschetz standard conjecture for all smooth projective complex varieties is equivalent to the following assertion for this family. For all $d,m,t,k,V$ as above the image in \eqref{eq:singleintro} is spanned by
\[
       u_*H^k(Y),\qquad \dim Y=k,\quad
      Y\ \text{smooth projective},\quad u\in\CH^k(Y\times V).
\]
\end{main}
For fixed $d,m$ and general $t$, the group $W_kH^k(V)$ vanishes for $0<k<d$. As $m$ varies, special fibres contain opens isomorphic to dense opens of every smooth irreducible projective $d$-fold. The remaining problem is to construct the cycles in Theorem~\ref{thm:C} at these parameters. Proposition~\ref{prop:kernel} computes the kernel of \eqref{eq:singleintro}. For $m\ge3$, Proposition~\ref{prop:trees} shows why partitions of the coordinates give no reduction in the source dimension.

\subsection{Relation to earlier work}
Tankeev proved the Lefschetz standard conjecture for the fibre product of three elliptic surfaces with pairwise disjoint discriminant loci over a smooth projective curve \cite[theorem on p.~615]{TK19}. For two smooth projective surfaces mapping onto the same smooth projective curve, Tankeev states that $B$ holds for every smooth projective model of their fibre product when the geometric generic fibre of the first map has genus two \cite[Corollary~3.3]{TK20}. For an elliptic base $E$, the fibre product of $n$ surfaces over $E$ is the zero fibre of
\[
   (p_1-p_n,\ldots,p_{n-1}-p_n):\prod_iY_i\longrightarrow E^{n-1}.
\]
For surjective $p_i$ this map is dominant, and the fibre product has the expected dimension by flatness over the smooth curve. Thus Theorem~\ref{thm:A} treats smooth fibre products over $E$ with any number of factors and arbitrary fibre genera. Tankeev's results allow bases of higher genus and his two-surface result allows birational models.

The polarization argument that passes from a spanning family to an inverse has close precedents in Charles \cite[Proposition~8]{Charles} and Vial \cite[Proposition~3.19]{Vial}. Our problem is to construct the spanning family. The generic vanishing and structure theorems of Liu, Maxim and Wang \cite[Corollary~4.8 and Theorem~5.5]{LMW} describe the simple perverse sheaves of Euler characteristic zero. In the convolution setting, compare Kr\"amer \cite[Lemma~4.3]{Kr}, working with $\ell$-adic coefficients under a generic vanishing hypothesis. For the case where the closure of the sum of two irreducible subvarieties $X,Y$ has dimension less than $\dim X+\dim Y$, see also Podelski \cite[Proposition~2.4]{Po}. Here we pass from constituents to morphisms on fibres. The two geometric steps are the construction of restriction and trace maps from smaller quotients and the treatment of the strata introduced by compactification.

The equations over a torus include classical families of covers. For instance, a variable $y$ with the factor $y^{-m}$ gives cyclic covers, including the covers of a product of projective lines in Arapura \cite[Corollary~3.9]{Ara} for prime $m$. His conclusion there is the generalized Hodge conjecture for a toroidal resolution. For the one-equation families we compare the results of Beukers--Cohen--Mellit, Gugiatti--Rodriguez Villegas and Zheng in Section~\ref{sec:scalar}. Section~\ref{sec:hyperplane} relates the last theorem to the projective incidence correspondence and the cohomology of singular hypersurfaces.

\tableofcontents
\section{Algebraic correspondences and the lowest weight}\label{sec:cycles}
If $Y$ and $X$ are smooth projective, $u\in\CH^{\dim Y+b}(Y\times X)$ acts on cohomology by pullback, cup product and proper pushforward, raising the degree by $2b$. The same convention applies when $X$ is smooth and quasi-projective. We first record a form of the polarization argument allowing several source degrees and Tate twists. Vial \cite[Proposition~3.19 and Remark~3.20]{Vial} uses precisely the combination of a polarization, transposition and the Cayley--Hamilton theorem in the corresponding range of homological degrees. In \cite[Proposition~8 and Remark~9]{Charles} the source is $H^{2l-k}(S)$ for a smooth projective scheme $S$ of dimension $l\ge k$ satisfying the conjecture through degree $k-2$. We will use inverse polarizations on the full cohomology of the sources.

\begin{lem}\label{lem:gram}
Let $X$ and the $Y_i$ be smooth projective, and fix $0\le k<d=\dim X$. Suppose finitely many algebraic correspondences $u_i$ give a surjection
\[
   u:\bigoplus_i H^{k-2b_i}(Y_i)(-b_i)\longrightarrow H^k(X),
       \qquad u=\sum_i u_i ,
\]
where the $Y_i$ satisfy $B$. Then $B_k(X,h)$ holds for every $h$. It is enough to check spanning after extension of scalars to $\C$.
\end{lem}
\begin{proof}
Let $a_i=\dim Y_i$ and $p_i=k-2b_i$. Discard zero summands. Identify a complementary-degree class $\alpha$ with the functional $y\mapsto\int\alpha\,y$ on every factor. On each source fix an algebraic inverse polarization $P_i:H^{2a_i-p_i}(Y_i)\to H^{p_i}(Y_i)$, using Poincar\'e duality and the common Tate twist on the dual of the direct sum. Here and below we suppress the common one-dimensional target of pairings. To check existence write $p=p_i$, $a=a_i$, and denote the source Lefschetz operator by $L$. For $p\le a$, the projector onto $L H^{p-2}$ in degree $p\ge2$ is
\[
             L (L^{a-p+2})^{-1} L^{a-p+1}.
\]
Iteration gives the primitive blocks. On $L^v H^{p-2v}_{\rm prim}$ use the form
\[
   (x,y)\longmapsto (-1)^{e(e-1)/2}\int_{Y_i}x\,y\,L^{a-p},
     \qquad e=p-2v .
\]
These blocks are orthogonal. The Hodge--Riemann relations give positivity with the convention $Q(Cx,\bar x)>0$ for the Weil operator $C$. Tate twists preserve $C$. Thus the inverse form, given by the signs, projectors and $(L^{a-p})^{-1}$, is algebraic. For $p>a$ transport the form from degree $2a-p$ by hard Lefschetz. With $D=L^{p-a}$ this gives $P_p=D P_{2a-p}\,{}^tD$, indexing the two inverse pairings here by degree.

The image of $\,{}^t u$ in the dual of the source is a Hodge substructure. The dual polarization is nondegenerate there. A vector in the radical would be orthogonal to its Weil conjugate. Since $\,{}^t u$ is injective,
\[
    R=\sum_i u_i P_i\,{}^t u_i\in\CH^k(X\times X)
\]
induces an isomorphism $H^{2d-k}(X)\to H^k(X)$. Fix $h$, put $T=R L_h^{d-k}$ and let $p_T(z)$ be its characteristic polynomial on $H^k(X)$. If this space is nonzero, the cycle
\begin{equation}\label{eq:CH}
 {\displaystyle
       -\frac{1}{p_T(0)}
        \left(\frac{p_T(z)-p_T(0)}{z}\right)_{\!z=T}\circ R}
\end{equation}
has the desired action. For zero cohomology take zero. This uses no projector on $X$.
\end{proof}

We use stability of $B$ under products and its validity for curves and surfaces \cite[Proposition~4-3\textup{(1), (2)}]{Kleiman}. The dimension condition for a surface $Y$ holds over $\C$, since Hodge symmetry and the tangent space of the Picard variety give $b_1(Y)=2\dim\mathrm{Pic}^0(Y)$. We recall how the other standard conjectures in the introduction follow. Subtract from the diagonal the already constructed projectors onto degrees $<k$ and $>2d-k$ to get $E$, starting with $k=0$. Then $E L_h^{d-k} E$ acts only from $k$ to $2d-k$. Left composition by the algebraic inverse gives the $k$-th projector and its transpose gives the opposite projector. The middle one is the remainder. The signed primitive projectors in Lemma~\ref{lem:gram} now give algebraic polarizations. An algebraic class with all its intersection numbers zero must vanish, by pairing it with its signed Lefschetz dual. Positivity on primitive algebraic classes is the Hodge--Riemann relation.

For finite \'etale covers of strata this use of graph closures, transfer and lowest-weight localization appears in Zheng \cite[proof of Theorem~11.1, p.~78]{Zheng2}. We record the argument for proper generically finite covers in a fixed degree.

\begin{lem}[Closing graphs over an open set]\label{lem:graphs}
Let $V\subset X$ be dense open with $X$ smooth projective of dimension $d$. For $k<d$ suppose $W_kH^k(V)$ is spanned, after restriction, by algebraic correspondences from varieties satisfying $B$. Filter $X\setminus V$ by closed sets with smooth connected strata $S$ of codimension $c_S$ in $X$. Suppose each stratum with $2c_S\le k$ admits a proper surjective generically finite map $p:U\to S$ with $U$ open in a smooth projective $Y$ satisfying $B$ and $\dim Y=\dim S$. Then $B_k(X,h)$ holds for every $h$.
\end{lem}

\begin{proof}
By the lowest weight theorem \cite[Corollaire~3.2.17]{DelHII}, the image of $H^k(X)$ in $H^k(V)$ is exactly $W_k H^k(V)$. Set $j=2d-k$. By Borel--Moore localization and duality the kernel comes from
$H_j(X\setminus V)\to H_j(X)$. The target is pure of weight $-j$. We use strictness \cite[Th\'eor\`eme~2.3.5]{DelHII} to pass to $W_{-j}$ in the source. Throughout this argument $H_i^{\BM}$ has weights $\ge-i$, by duality with compactly supported cohomology and \cite[Th\'eor\`eme~8.2.4 and Proposition~8.3.9]{DelHIII}, applied to a compactification and its boundary.

Take a closed union $Z$ in the filtration and an open stratum $S$ in $Z$, of dimension $e$. Restrict a class of $W_{-j}H_j(Z)$ to $H_j^{\BM}(S)$. It is zero if $2e<j$. Otherwise $p_*:H_j^{\BM}(U)\to H_j^{\BM}(S)$ is surjective by the projection formula applied to $p^*\alpha\cap[U]$, and is still surjective on $W_{-j}$ by strictness. The map $H_j(Y)\to H_j^{\BM}(U)$ surjects onto that weight step since $H_{j-1}(Y\setminus U)$ has weights at least $1-j$.

Let $\Gamma$ be the closure of the graph in $Y\times Z$. The graph is already closed over $S$ by properness of $p$ and separatedness of $Y$. Lift the required class from $H_j(Y)$, take its Poincar\'e dual in $H^{2e-j}(Y)$, pull back to a smooth projective resolution of $\Gamma$ preserving the graph over $S$, cap with its fundamental class and push to $Z$. This produces a class of $W_{-j}H_j(Z)$ with the required restriction. Subtract it and use strictness of localization to continue on $Z\setminus S$. The maps so constructed into $H^k(X)$ are precisely the correspondences
\[
           [\Gamma]_*: H^{k-2c_S}(Y)(-c_S)\to H^k(X).
\]
They complete the span, so Lemma~\ref{lem:gram} applies.
\end{proof}

We use the following variant on the interior. Let $D$ be smooth projective, $p:V'\to V$ finite \'etale, $a:V'\to D$ any morphism. Then $(a,p)_*[V']$ is a cycle on $D\times V$ proper over $V$. Its closure in $D\times X$ acts after restriction as $p_*a^*$. This follows from the projection formula. In particular the construction requires no morphism from a chosen projective completion of $V'$ to $X$.

\subsection{A criterion on a dense open}
For a smooth quasi-projective $d$-fold $V$ put
\[
   \src^k(V)=\sum_{\substack{Y\ {\rm smooth\ projective}\\\dim Y=k}}
       \ \sum_{u\in\CH^k(Y\times V)}u_*H^k(Y),\qquad
    \cD^k(V)=W_kH^k(V)/\src^k(V).
\]
Taking the closure of a representative cycle in $Y\times X$ for a smooth projective completion $X$ shows that the images lie in $W_kH^k(V)$. The same argument shows that vanishing of $\cD^k(V)$ persists under restriction to smaller dense opens, since $H^k(X)$ supplies the lowest weight on both opens.

\begin{prop}\label{prop:criterion}
If $B$ holds in every dimension, $\cD^k(V)=0$ for all $0\le k<d$. Conversely it suffices, in an induction on $d$, to prove this vanishing for $0<k<d$ on one dense smooth open in each birational class of irreducible smooth projective $d$-folds. The open may depend on $k$.
\end{prop}
\begin{proof}
Under $B(X)$, take a smooth complete intersection $j:Y\hookrightarrow X$ of dimension $k$ for a very ample polarization. Compose $j_*$ with an algebraic inverse of $j_*j^*=L^{d-k}$, then restrict the resulting cycle to $Y\times V$. This gives a surjection onto $W_kH^k(V)$.

Conversely, shrink the given open to identify it with a dense open of $X$. Use points in degree zero. In positive degrees take a finite spanning collection and close representatives in $Y\times X$. All the $Y$ satisfy $B$ by induction. For each smooth stratum of the complement take a resolution of its closure that is an isomorphism over the stratum. This also has smaller dimension. Lemma~\ref{lem:graphs} proves the claim.
\end{proof}

We will also use the following consequence. Under $B$ in dimensions $<d$, a map to $H^k(V)$ given by a correspondence on a smooth projective $e$-fold $Y$, $e<d$, from $H^{k-2a}(Y)(-a)$ with $a\ge0$, has image in $\src^k(V)$. Indeed for $p=k-2a\ge0$ one obtains a surjection onto $H^p(Y)$ from a $p$-fold as above if $p\le e$. If $p>e$, use $Y\times\PP^{p-e}$ and integrate against a point class on the second factor. Finally adjoin $\PP^{2a}$ and pair with its middle linear class. Negative source degrees contribute zero.

\subsection{Specialization along the smooth locus}
\begin{lem}\label{lem:spec}
Let $f:\cX\to B_0$ be a smooth projective family of relative dimension $d$ over a smooth connected complex variety. If $B$ holds on the fibres over a nonempty Zariski open, then it holds on every fibre.
\end{lem}
\begin{proof}
Fix a relative polarization and $k<d$. Its inverse Lefschetz map is a flat section of the Hom local system from $R^{2d-k}f_*\Q$ to $R^kf_*\Q$. Choose a countable algebraically closed subfield of $\C$ over which the family, polarization and open are defined. Take a complex point of the open mapping to the generic point of the base over this field. A cycle giving the inverse at that point is defined over a finitely generated extension of the function field. Spreading its components and shrinking yields a cycle on the pullback of $\cX\times_{B_0}\cX$ to a smooth irreducible variety $D$ dominant over $B_0$, with flat components of the prescribed relative dimension. We can do this while retaining the complex point, since the embedding of the enlarged field in $\C$ defines a point over the generic point of the model of $D$.

The fibre classes are restrictions of the total class by flatness, hence give a flat section on $D$. Equality with the required map at one point gives equality throughout $D$. Its image in $B_0$ contains a dense open. For any remaining point take an irreducible curve through it with generic point in that open. After normalizing the curve and making a finite cover, the generic point lifts to $D$, by taking a closed point of the fibre over the function field. Close the resulting cycle over the new smooth curve. Its dominating components are flat over the curve, so their classes still restrict to the required map at a point over the given one. The case of a zero-dimensional base is immediate. Having obtained an inverse for the relative polarization, compose it with the other polarization and use the polynomial in \eqref{eq:CH} to change polarizations.
\end{proof}

\begin{lem}\label{lem:norm}
Let $f:M\to A_0$ be a projective morphism of smooth varieties with $M$ irreducible. Write $Z=f(M)_{\rm red}$, $z=\dim Z$ and $d=\dim M-z$. If $B$ holds for the smooth fibres over a dense open of $Z$, then it holds for every smooth connected component of dimension $d$ of any scheme-theoretic fibre.
\end{lem}
\begin{proof}
Use the Stein factorization $M\xrightarrow{p}S\xrightarrow{h}Z$, with $S$ normal and $h$ finite. The map $p$ is projective by the graph construction. A component $X$ as in the statement is set-theoretically $p^{-1}(y)$ for a point $y\in S$, since $p$ has connected fibres. The closed immersion $p^{-1}(y)\hookrightarrow X$ is then an isomorphism since $X$ is reduced. For $x\in X$ the equality $\ker df_x=T_xX$ gives $\operatorname{rank}df_x=z$. Locally on $A_0$ choose a map $\pi$ to $\A^z$ such that $\pi f$ is submersive at $x$. By completing its coordinates to a regular system of parameters we obtain a smooth irreducible slice $U$ through $x$ of dimension $z$, \'etale over $\A^z$ after shrinking.

Over this neighbourhood form $S\times_{\A^z}U$ using $\pi h$. It is \'etale over $S$, hence normal and pure of dimension $z$. The graph of $p|_U$ is a closed section over $U$. It is an irreducible component by dimension, hence open by normality. Thus $p|_U$ is \'etale, $S$ is smooth at $y$ and $p$ is smooth at $x$. This holds along all of $X$.

Properness gives a smooth open neighbourhood of $y$ over which $p$ is smooth. Above general points of $Z$ the finite map $h$ is \'etale and the fibres of $p$ are open and closed in the fibres of $f$. Restricting the inverse correspondences to such components gives $B$ there. Lemma~\ref{lem:spec} for $p$ now proves $B(X)$.
\end{proof}
\section{Perverse direct images and quotients of semi-abelian varieties}\label{sec:direct}

\subsection{Weights and lifts}
We use the middle perverse $t$-structure. In formulas for weights we work with algebraic mixed Hodge modules, using the same notation for a module and its underlying complex of sheaves. We recall our conventions. For a complex $K$ of weights $\ge w$, the module $\pv H^b K$ has weights $\ge w+b$. The functors $Rf_*$ and $f^!$ preserve lower bounds. Dually, $Rf_!$ and $f^*$ preserve upper bounds. Morphisms in the abelian category are strict for weights. Polarizable pure Hodge modules of fixed weight are semisimple, and a pure complex splits into its shifted cohomology modules. We use Saito's strictness, semisimplicity and projective direct image theorems \cite[5.1.14, 5.2.13 and 5.3.1]{Sai88}. For the algebraic operations, intermediate extensions and weight conventions see \cite[Theorems~0.1 and 3.21, \S\S4.1--4.4 and (4.5.1)--(4.5.7)]{Sai90}. For the perverse $t$-exactness statements, see \cite[\S5.3]{dCM}. In particular $Rf_*$ preserves $\pv D^{\le0}$ for an affine $f$, and $f^*[h]$ is perverse exact for a smooth map of relative dimension $h$.

A rank-one local system of finite order can be treated by taking a finite \'etale cover on which it is trivial, then taking the corresponding character space. All statements about such a system and weights are understood this way, with complex scalars in the character spaces. In forming algebraic correspondences we use the maps of the covers and check their joint span after extending scalars.

Let $W$ be smooth quasi-projective of pure dimension $m$, $F:W\to G$ a morphism, and $\cB$ the constant sheaf or a finite order rank-one local system as above. Put
\begin{equation}\label{eq:low}
   K=RF_*\cB[m],\qquad P_b=W_{m+b}\pv H^bK
          =\Gr^W_{m+b}\pv H^b K.
\end{equation}
The equality holds since $K$ has weights $\ge m$.

\begin{lem}\label{lem:lift}
There are morphisms $u_b:P_b[-b]\to K$ inducing the inclusions in \eqref{eq:low}. For each point $i_t:\{t\}\to G$ and integer $l$, the map obtained by summing their actions
\begin{equation}\label{eq:costspan}
    \bigoplus_b \Gr^W_{m+l}H^{l-b}(i_t^!P_b)
        \longrightarrow \Gr^W_{m+l}H^l(i_t^!K)
\end{equation}
is surjective.
\end{lem}
\begin{proof}
First use constant coefficients. Take a projective extension $\bar F:M\to G$ with $M$ smooth containing $W$ as a dense open, by resolving the graph of a compactification. For $j:W\to M$ and its closed complement $a:D\to M$, the cone of $\Q_M[m]\to Rj_*\Q_W[m]$ is $a_*a^!\Q_M[m+1]$. It has weights $\ge m+1$, since $a^!\Q_M[m]$ has weights $\ge m$ and the shift by one raises the bound by one. Applying $R\bar F_*$ preserves the bound. Thus $\pv H^b R\bar F_*\Q_M[m]$ maps onto $P_b$ by strictness. Split this pure quotient and apply projective decomposition to obtain $u_b$. On a finite cover one can average the resulting lifts over the deck group on source and target and then take character spaces.

The map $u_b$ factors through $\pv\tau_{\le b}K$. The inclusion of $P_b$ into $\pv H^bK$ surjects on weight $m+l$ after $H^{l-b}i_t^!$, since the quotient has weights $\ge m+b+1$. Apply $\Gr^W_{m+l}$ to the long exact costalk sequences for successive perverse truncations. At each step, subtract the image of a lift with the prescribed image in the highest remaining perverse cohomology. Exactness puts the difference in the image from the preceding truncation. Descending in $b$ proves \eqref{eq:costspan}.
\end{proof}

The underlying complex perverse sheaf of $P_b$ is in particular a summand of a projective perverse direct image on the finite cover, so the usual semisimplicity theorem applies \cite[Theorems~1.6.1 and 3.1.15]{dCM}.\par
Suppose the image closure $Z$ is irreducible of dimension $z$, and put $d=m-z$. On a dense smooth open of $Z$, the restriction of $P_{k-d}$ is, up to the shift by $z$, the local system with fibres
\begin{equation}\label{eq:genericweight}
   \im\bigl(H^k(\bar F^{-1}(t))\longrightarrow H^k(F^{-1}(t))\bigr)
         =W_kH^k(F^{-1}(t)).
\end{equation}
Here and in the generic-fibre argument we use constant coefficients. To see the assertion, choose a simple normal crossings boundary and shrink so that the compact family and its boundary intersections are smooth over this open. Then ordinary base change holds on the open by topological local triviality of the compact family with its boundary. Use the proof of Lemma~\ref{lem:lift} on this open and the lowest-weight theorem. Closed pushforward from the support preserves perverse degrees. The same choices can be made for finitely many maps and covers at once.
\subsection{Generic vanishing and adjunction}

Write $\cL_\chi$ for the rank-one complex local system of a character $\chi$ of $\pi_1(G)$. Recall the following results of Liu--Maxim--Wang \cite[Corollary 4.8 and Theorem 5.5]{LMW}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For a perverse sheaf $P$ on $G$, $H^a(G,P\otimes\cL_\chi)$ vanishes for $a\ne0$ and general $\chi$. In particular $\chi_{\rm top}(G,P)\ge0$.
\item If $P$ is simple with $\chi_{\rm top}(G,P)=0$, then
\begin{equation}\label{eq:LMW}
 P\simeq\cL_\rho\otimes q^*P'[h],\qquad
 q:G\longrightarrow G/S,\qquad h=\dim S>0 ,
\end{equation}
where $S$ is a connected semi-abelian subgroup and $P'$ is simple perverse with positive Euler characteristic.
\end{enumerate}
For a bounded constructible complex $K$ it follows that
\begin{equation}\label{eq:perseq}
 \dim H^b(G,K\otimes\cL_\chi)
       =\chi_{\rm top}(G,\pv H^b K)
                       \qquad(\chi\text{ general}).
\end{equation}
Indeed take one common open of characters for the finitely many perverse cohomology sheaves. The perverse spectral sequence has just one nonzero column. The Euler characteristic is invariant under rank-one twisting, as is seen by a finite stratification. By additivity and (a), if the left side vanishes, every simple composition factor of $\pv H^b K$ has zero Euler characteristic.

\begin{lem}\label{lem:adj}
Suppose a simple constituent of $P_b$ is given by \eqref{eq:LMW}. Set $Q=G/S$ and $\cA=\cB\otimes F^*\cL_\rho^{-1}$. There is a morphism of complexes of sheaves
\begin{equation}\label{eq:down}
      P'\longrightarrow R(qF)_*\cA[m+b-h]
\end{equation}
injective on zeroth perverse cohomology. In particular
\begin{equation}\label{eq:adjvan}
    H^{m+b-h}(W,\cA\otimes(qF)^*\cL_\chi)\ne0
                   \qquad (\chi\text{ general on }Q).
\end{equation}
\end{lem}
\begin{proof}
Take an inclusion of the simple summand over $\C$, compose with $u_b[b]$ and remove the twist. The result
\[
          q^*P'[h]\longrightarrow RF_*\cA[m+b]
\]
is injective on zeroth perverse cohomology. Its adjoint is \eqref{eq:down}. Applying $q^*[h]$ to this adjoint and then the counit recovers the original map. Exactness of $q^*[h]$ therefore gives the required injection. The Euler characteristic of the zeroth perverse cohomology on the right of \eqref{eq:down} is positive by additivity. Apply \eqref{eq:perseq} and the projection formula.
\end{proof}

\begin{lem}\label{lem:finite}
The restriction of $\rho$ in Lemma~\ref{lem:adj} to $\pi_1(S)$ has finite order. We may choose $\rho$ of the same finite order on $G$.
\end{lem}
\begin{proof}
Let $P$ denote the chosen simple summand of $P_b$. Use a projective extension of the map from the finite cover trivializing $\cB$. By the splitting in Lemma~\ref{lem:lift}, on a smooth dense open of the support of $P$ its underlying local system is a summand in an ordinary higher direct image of this proper map. Indeed, by projective decomposition $P[-b]$ is a summand of the shifted direct image over $\C$. Restrict and take ordinary cohomology, shrinking within the support so that the direct image in question is locally constant. On a nonempty open of a general coset of $S$ in the support, the summand is a sum of rank-one systems given by $\rho$. Proper base change identifies the ambient local system with a higher direct image over that open. By \cite[Corollaire~4.2.9\textup{(b)}]{DelHII}, the connected algebraic monodromy group has no nontrivial multiplicative quotient. Thus it acts trivially on each of the indicated lines. The open surjects on fundamental groups onto the coset, proving finiteness.

The exact sequence of fundamental groups of $S\to G\to Q$ is a split exact sequence of free abelian groups. Indeed semi-abelian varieties have vanishing $\pi_2$ and free abelian fundamental groups, by the torus fibration over an abelian variety. Extend $\rho|_{\pi_1(S)}$ by a splitting and absorb the remaining character, which comes from $Q$, into $P'$.
\end{proof}

\begin{rem}\label{rem:counit}
With $\rho$ finite, the twisted copy $q^*P'[h]$ in the target of the perverse counit
\begin{equation}\label{eq:counit}
 q^*\Big(\pv H^{b-h}R(qF)_*\cA[m]\Big)[h]
          \longrightarrow \pv H^b RF_*\cA[m]
\end{equation}
lies in the image of its lowest weight $m+b$. Indeed, by adjunction it lies in the image, and by hypothesis in the lowest weight of the target. The counit is a morphism with weights. Shifted smooth pullback increases the weight of a pure object by $h$, so strictness gives the assertion. We apply strictness to the morphism with rational coefficients on the finite covers, then take character spaces.
\end{rem}

\begin{lem}\label{lem:pos}
For constant coefficients, the sum of all simple constituents of $P_b$ with positive Euler characteristic underlies a rational pure Hodge summand. For a finite-order rank-one local system the same holds over a cyclotomic field containing the values of the characters involved.
\end{lem}
\begin{proof}
For each simple summand of Euler characteristic zero use Lemma~\ref{lem:finite} and restore the twist in the lowest weight of \eqref{eq:counit}. The source is
\[
 \cL_\rho\otimes q^*\!\left(
 W_{m+b-h}\pv H^{b-h} R(qF)_*\cA[m]\right)[h].
\]
The image contains the chosen summand. The source has Euler characteristic zero by multiplicativity for the bundle over each stratum of the quotient, since $\chit(S)=0$ and a rank-one twist preserves Euler characteristic. By nonnegativity all simple constituents of the image have Euler characteristic zero.

Use a common cyclotomic field $E$ for the finitely many characters. Work with rational Hodge modules with an action of $E$, taking the character idempotents on the regular systems tensored with $E$ of type $(0,0)$. Tensor products of such systems are taken over $E$. Pure objects with this action are semisimple, since one can make a rational splitting $E$-linear by averaging with the separability idempotent of $E/\Q$. At a fixed embedding in $\C$ the joint image is exactly the sum of the constituents of Euler characteristic zero. A pure complement gives the assertion. For constant coefficients one can also restrict scalars and compose with the field trace on the target. After complexification the joint image then sums the images over all embeddings, each of which still has only constituents of Euler characteristic zero. The rational image therefore gives the same sum.
\end{proof}

\subsection{Restriction from a quotient fibre}
Let $Z$ be the irreducible closure of $F(W)$, $z=\dim Z$ and $d=m-z$. For the next proposition suppose $W=\prod_i U_i$ and $F=\prod_i f_i$ as in Theorem~\ref{thm:B}, allowing factors of arbitrary dimensions. Write $V_g=F^{-1}(g)$.

\begin{prop}\label{prop:generic}
Suppose $P$ is a simple summand of $P_{k-d}$ with constant input coefficients, support $Z$, and Euler characteristic zero. Write it as in \eqref{eq:LMW}, with $\rho$ finite of order $n$ equal to its order on $\pi_1(S)$. For general $g\in Z$ its summand in \eqref{eq:genericweight} is contained in the image, up to a constant coefficient line, of
\begin{equation}\label{eq:restriction}
 H^k((qF)^{-1}(qg),F^*\cL_\rho^{-1})\longrightarrow H^k(V_g,\C).
\end{equation}
One can use just the lowest weight on the left. After pulling the $f_i$ back by the cyclic isogeny defined by $\rho$, the maps needed for this span are restrictions and finite traces from fibres over $G/S$.
\end{prop}
\begin{proof}
The support description gives $Z=q^{-1}(Z')$ for $Z'=\supp P'$, with $\dim Z'=z-h$. Apply \eqref{eq:down} with $b=k-d$. On a dense smooth open of $Z'$, take ordinary cohomology in degree $-(z-h)$ and pull back by $q$. The counit gives precisely the restriction in \eqref{eq:restriction}, since $m+b-h-(z-h)=k$. To justify the fibre description, take simultaneous generic base change for $F$ and $qF$ and for the covers used for the coefficients. The counit is the restriction of sections from inverse images of neighbourhoods of $qg$ to the inverse images of neighbourhoods of $g$. Its map on the fibres under these identifications is ordinary restriction. The composite on the original summand agrees with its inclusion given by $u_b$ on this open. The target summand lies in weight $k$, so strictness for the restriction on the finite cover permits using just the lowest weight on the left.

For clarity we describe the underlying rational correspondences. The cover $\pi:\tG\to G$ of degree $n$ is obtained by taking the quotient of the multiplication-by-$n$ cover by the kernel of the resulting character on its deck group. On $U_i$ take the pullback by $f_i$. If this pullback is trivial one may choose a single lift. Write $p:\tW\to W$ for the product of these finite \'etale covers. The coefficient on the left of \eqref{eq:restriction} becomes constant on
\[
          \widetilde D_y=(qFp)^{-1}(y),\qquad y=qg,
\]
because the individual lifts multiply to a lift of $Fp$. The map $qFp$ is a product of maps to $G/S$. Every connected product of components in $\tW$ has image closure $Z'$ there. For general $g$, $\widetilde D_y$ is smooth, and its lowest weight is supplied by any smooth projective compactification $D_y$. On each connected component of $p^{-1}(V_g)$ the chosen trivialization and that from the constant fibre over $g$ differ by a scalar. Thus restriction of a lifted class followed by finite trace on each such component, with these scalars and division by the total degree, gives the original restriction. The graph construction after Lemma~\ref{lem:graphs} gives the stated rational cycles. Only the spanning calculation uses the scalars.
\end{proof}

The argument works simultaneously for the finitely many simple summands required in any given application. A general $g\in Z$ has $qg$ general in each of the finitely many images, since the respective quotient maps on the supports are surjective.
\section{The cohomology of a general fibre on the open product}\label{sec:open}

We begin the proof of Theorem~\ref{thm:B}. We induct lexicographically on $(s,m)$, with $s=\dim G$ and $m=\sum_i\dim U_i$. The case $s=0$ follows by taking the product of smooth projective completions of the factors. A constant factor can be split off with its completion, including in the boundary construction. We may therefore assume the factors are nonconstant and of positive dimension. Put $z=\dim Z$, $d=m-z$.

Choose smooth projective completions $Y_i$ with simple normal crossings boundary on which the $f_i$ extend to morphisms $\bar f_i:Y_i\to\bar G$, by resolution of the graph and boundary. Set
\[
  M_i=\bar f_i^{-1}(G),\qquad g_i=\bar f_i|_{M_i},
  \qquad W^+=\prod_i M_i,\qquad F^+=\prod_i g_i.
\]
Each $g_i$ is projective. The projective model in Section~\ref{sec:compact} will be unchanged on $W^+$. The fibre $V_g$ is dense in $V_g^+=(F^+)^{-1}(g)$ for general $g$, since each component of $W^+\setminus W$ has smaller dimension and either misses the general fibre or meets it in smaller dimension. We will apply Lemma~\ref{lem:graphs} using $V_g^+$ as the open set.

\begin{prop}\label{prop:openspan}
Under the induction hypothesis, for general $g$ and $k<d$, $W_kH^k(V_g^+)$ is spanned by algebraic correspondences from smooth projective varieties satisfying $B$.
\end{prop}
\begin{proof}
Write $K_i=Rg_{i*}\Q_{M_i}[m_i]$ with $m_i=\dim M_i$. For a curve, $g_i$ is finite onto its image, so $K_i$ is perverse. For a surface with two-dimensional image, positive-dimensional fibres have dimension one and occur over finitely many points. Thus $g_i$ is semismall onto its image. Apply \cite[Proposition~4.2.1]{dCM} on that image and then closed pushforward to see that $K_i$ is perverse.

If $M_i$ is a surface with a curve as image, use Stein factorization
\[
           M_i\xrightarrow{\pi_i}D_i\xrightarrow{h_i}G .
\]
Here $D_i$ is a smooth curve, $h_i$ is finite, and $\pi_i$ has connected fibres. There is a splitting
\begin{equation}\label{eq:stein}
     K_i=Rh_{i*}\Q_{D_i}[2]\oplus K_i^+,\qquad
                        K_i^+\in\pv D^{\ge0}.
\end{equation}
Before applying $Rh_{i*}$ the injection is the pullback unit. It splits by cup product with a relative ample class and the trace, divided by the degree on a general fibre. The composite is the identity on the constant sheaf, as may be tested at a general point. On the smooth locus of $\pi_i$ this accounts for all negative perverse degrees. A remaining negative punctual summand in the projective decomposition of $R\pi_{i*}\Q[2]$ would give by duality a positive punctual summand, forcing cohomology in degree at least three on a curve fibre by proper base change. This proves \eqref{eq:stein}. In the other cases put $K_i^+=K_i$.

Let $\mu:G^n\to G$ be multiplication. We have a direct sum decomposition of
\[
             RF^+_*\Q[m]=R\mu_*\Bigl(\boxtimes_i K_i\Bigr)
\]
whose terms using a first summand of \eqref{eq:stein} are in the image of pullback from the system with $M_i$ replaced by $D_i$. In such a system the image closure is unchanged and $m$ decreases. On general fibres the maps are ordinary pullbacks, by the unit construction and generic base change. A smooth projective compactification of the replacement fibre satisfying $B$ is available by induction. Its cohomology supplies the lowest weight on that fibre, and the pullback is realized by the graph to the compactification.

Consider the remaining direct summand $K^+=R\mu_*(\boxtimes_i K_i^+)$. By \eqref{eq:perseq} and K\"unneth,
\[
     R\Gamma(G,K^+\otimes\cL_\chi)
        \simeq\bigotimes_i R\Gamma(G,K_i^+\otimes\cL_\chi)
\]
has no negative cohomology for general $\chi$. This uses the ordinary direct image for $\mu$. Hence every simple constituent of $\pv H^bK^+$ for $b<0$ has Euler characteristic zero.

On an open of $Z_{\rm reg}$ where the maps on cohomology above are maps of local systems, take the sum of the replacement images in degree $k$. Its intersection with $W_k$ is the sum of the images of their lowest weights, by strictness of the direct sum of pullbacks on each fibre. Take a complement to this intersection in the semisimple system \eqref{eq:genericweight} for $F^+$. Projection to the summand from $K^+$ is injective on this complement, since its kernel lies in the sum of the replacement images. Thus the simple constituents of the complement occur in the restriction of $\pv H^{k-d}K^+$. Here one takes account of the shift by $z$ on $Z$. Shrinking the open preserves irreducibility of local systems, by surjectivity on fundamental groups. The intermediate extensions of the constituents thus have support $Z$, are summands of $P_{k-d}$ and have Euler characteristic zero.

Apply Proposition~\ref{prop:generic} to each of these summands. The compactifications of the quotient fibres can be chosen to satisfy $B$ by induction, since the target dimension is smaller and finite \'etale covers of the individual factors still have dimension at most two. The resulting graph correspondences complete the required span.
\end{proof}
\section{A compactification by blow-ups of boundary intersections}\label{sec:compact}

\subsection{Resolving the product map}
Keep the notation of Section~\ref{sec:open}. On $Y_i$ the boundary of $M_i$ is a union of components of the simple normal crossings boundary of $U_i$. Indeed the boundary of $G$ in $\bar G$ is Cartier, and the pullback of its defining divisor is supported on $Y_i\setminus U_i$. To a prime component $D$ of $Y_i\setminus M_i$ associate the vector $v_D\in\Z^u$ of orders of the torus coordinates in a trivialization of the $T$-bundle above an open of $A$. Changes of frame are by units. At every such component $v_D\ne0$, since at least one coordinate has value zero or infinity generically there.

Let $Y=\prod_iY_i$. Use the same labels for the pulled-back divisors. The rational map to $G$ locally has the form
\begin{equation}\label{eq:normal}
           F=\Bigl(\prod_{D\in J} z_D^{v_D}\Bigr)\,b ,
\end{equation}
where $z_D$ are local equations of the components through the point and $b$ is a regular $G$-valued function, itself a product of functions on the factors. In fact, after dividing by the indicated monomials on a factor, the toric coordinates are units, as seen from their divisors in the regular local ring. The map to $A$ is already regular. This verifies the assertion on the factor and the product law gives \eqref{eq:normal}.

For a smooth fan the following subdivision uses the procedure of De Concini and Gaiffi \cite[\S4, Proposition~4.1, Lemmas~4.1--4.2 and Theorem~4.1]{DG}. We give the argument for the boundary divisors of $Y$ with a different rule for selecting the next pair.

\begin{lem}\label{lem:blow}
There is a sequence of blow-ups, each along the transverse intersection of two components of the current boundary, after which each row of the order matrix has constant weak sign among the components through any given point. The resulting smooth projective variety $M$ carries a morphism $\bar F:M\to\bar G$ extending $F$. The blow-ups leave $W^+$ unchanged.
\end{lem}
\begin{proof}
Take one row at a time. For a pair of meeting components with opposite signs write their entries as $p,-q$ with $p,q>0$. Blow up the entire intersection for a pair maximizing $p+q$. The strict transforms no longer meet. Each exceptional component has entry $p-q$ and the resulting boundary remains simple normal crossings, as one sees from the two coordinate charts. No new meeting pair of old components is created.

If $p>q$, a new pair with an old negative component of entry $-c$ has sum of absolute values $p-q+c<p+c$, and the old components of entries $p,-c$ met before the blow-up. This includes $c=q$ for the original negative component. The case $p<q$ is symmetric, and equality gives entry zero. Components over distinct connected components of the centre are disjoint. Thus the current maximum and then the number of pairs attaining it decrease lexicographically. This proves termination. Previously treated rows retain their sign property, since the new entries are sums of entries from meeting components.

Apply \eqref{eq:normal} on the resulting charts. In each coordinate either a monomial or its inverse is regular, so the toric part extends to $(\PP^1)^u$. Multiplication by the unit in $G$ extends through its action on $\bar G$. These extensions agree on the common dense open and hence glue. All centres lie off $W^+$. The remaining boundary components of $Y\setminus W$, absent from $Y\setminus W^+$, stay transverse to these constructions in the same coordinates.
\end{proof}

\subsection{The map on a boundary stratum}
For the splitting on the boundary for a single primitive character in a family of products of curves, compare Zheng \cite[Appendix~E.2, pp.~75--76]{Zheng}. Here the image lattice of the normal directions need not be saturated.

Consider a stratum of $Y\setminus W^+$ determined by exactly the labels $J$, with $l=|J|>0$. Treat connected components separately. It is a product of smooth strata on the factors. In the $l$ normal coordinates the construction of Lemma~\ref{lem:blow} subdivides the positive orthant by inserting the sum of two generators in each affected two-dimensional face and subdividing the cones containing that face. Indeed on the chart with coordinates $z_1,z_2/z_1$ the orders are $v_1+v_2,v_2$, and the other chart gives $v_1,v_1+v_2$. Each resulting cone is generated by part of a lattice basis.

Let $\sigma$ be a cone with relative interior in the interior of the old orthant. Put
\[
  L_\sigma=\Z^J\cap\operatorname{span}_{\R}\sigma,\qquad
  R_\sigma=(\Gm)^J/T_{L_\sigma},\qquad
  A_J:\Z^J\to\Z^u,\quad e_D\mapsto v_D .
\]
Here $T_{L_\sigma}$ has cocharacter lattice $L_\sigma$. The new stratum over the old one is a torsor under $R_\sigma$. To see this, use the monomial charts just described. The coordinates vanishing along the stratum correspond to generators of $\sigma$, and the invertible orbit coordinates are characters annihilating $L_\sigma$. A change of normal equations multiplies these characters by the same monomials in the transition units restricted to the old stratum. Thus the torsor becomes trivial when the normal lines are trivialized.

Refine the old strata into finitely many products $\prod_i W_i$ of smooth locally closed pieces on which these lines and the required torus bundles on boundary factors are trivial. One can take a dense open of triviality on each factor and continue on its complement. On a factor in the interior use $W_i=M_i$, with no choice of frame. Boundary factors have dimension at most one. The refinement may be made in a closed filtration, first by the boundary strata and then on their successive differences. Over each such piece the new stratum is a product with $R_\sigma$.

The stratum maps into $G$ precisely when $A_J(\sigma)=0$. Otherwise a toric coordinate has value zero or infinity there. In the former case the map is
\begin{equation}\label{eq:stratum}
         (w,y)\longmapsto a(w)\theta(y),\qquad
  a(w)=\prod_i a_i(w_i),\qquad \theta:R_\sigma\to T .
\end{equation}
Here $\theta$ is induced by $A_J$ and $a_i$ is $g_i$ on an interior factor. On a boundary factor $a_i$ is the leading $G$-valued coefficient in \eqref{eq:normal}, computed in the chosen frames. Equivalently divide the toric coordinates in each trivialization by their normal monomials, and restrict the remaining units. Changing the frame acts on $R_\sigma$ by the corresponding translation, so this construction gives \eqref{eq:stratum} on the whole piece. Since $A_J$ has nonzero columns, its induced image $H=\im\theta$ is a positive-dimensional subtorus.

\subsection{Finite covers of the boundary fibres}
Discard the finitely many pieces whose image closure is smaller than $Z$, since they miss a general $g$. For the remaining pieces $Z$ is $H$-stable by \eqref{eq:stratum}. Let $q:G\to G/H$ be the quotient. The image $qZ$ is closed, since $q^{-1}(qZ)=Z$ and $q$ is open. Split $R_\sigma=K_0\times R'$ with $K_0=(\ker\theta)^0$ and $\theta':R'\to H$ an isogeny. Choose $\nu:H\to R'$ and $N>0$ with $\theta'\nu=[N]_H$ by clearing denominators in the inverse map on cocharacter lattices.

Pull each $a_i$ back by $[N]:G\to G$. On the resulting finite \'etale cover $p_i:W_i'\to W_i$ let $a_i'$ denote the lift with $(a_i')^N=a_i p_i$. Put $a'=\prod_i a_i'$. The inverse image of the equation $qa=qg$ splits into the disjoint union of
\[
          B_\eta=\{w':qa'(w')=\eta\},\qquad \eta^N=qg.
\]
For each $\eta$, choose $\lambda\in G$ with $\lambda^N=g$ and $q\lambda=\eta$, adjusting any lift by an $N$-th root in $H$. Over $B_\eta$ the $R'$-coordinate of a solution of \eqref{eq:stratum} is
\[
            \kappa\,\nu\bigl(\lambda/a'(w')\bigr),
                 \qquad \kappa\in\ker\theta',
\]
and the $K_0$-coordinate is free. Thus the entire fibre on the piece has a finite \'etale surjective cover by the disjoint union of the $B_\eta\times K_0$ indexed by $(\eta,\kappa)$ with $\eta^N=qg$ and $\kappa\in\ker\theta'$.

On each product of connected components of the $W_i'$ the image closure of $qa'$ is an irreducible component of $[N]^{-1}(qZ)$. Indeed the map to $\prod W_i$ is onto and $[N]$ is finite. Each exceptional closed subset in such a component has proper closed image in $qZ$. Hence, for general $g$, all the nonempty fibres $B_\eta$ in question admit the projective compactifications satisfying $B$ supplied by induction on $s$. Compactifying $K_0$ by a product of projective lines gives the required smooth projective varieties covering the boundary pieces in the sense of Lemma~\ref{lem:graphs}.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:B}]
The image of $M$ in $\bar G$ is the closure of $Z$. Over $Z_{\rm reg}$ apply generic smoothness to $M$ and to the closed boundary intersections, omitting the images of nondominating ones. For general $g$, the fibre is smooth of dimension $d$ with simple normal crossings boundary. Intersect the resulting open with the smooth loci required for the finite stratifications above, so that all the strata used on the fibre are smooth. These choices establish part~\textup{(i)}.

For $d>0$, apply Lemma~\ref{lem:graphs} with Proposition~\ref{prop:openspan} on $V_g^+$ and the finite covers just constructed on its complement. This proves $B$ for general $g$. For $d=0$ the conclusion is immediate. Lemma~\ref{lem:norm} applied to $\bar F$ gives part~\textup{(ii)} and completes the induction.
\end{proof}

\begin{rem}
The same proof applies to any projective toroidal modification of this product that is unchanged over $W^+$ and is given on the boundary orthants by compatible subdivisions into cones generated by parts of lattice bases, with each order row of constant weak sign on each cone. Indeed the proof uses only the monomial charts, the orbit lattices and the transversality of the remaining boundary components. For curve factors these are subdivisions of the orthants indexed by the punctures where the maps fail to extend to $G$.
\end{rem}

\subsection{Testing a parameter on the boundary strata}\label{sec:limits}
A sufficient test for an individual parameter in the dominant case is surjectivity of the differential on the original fibre and on each nonempty boundary stratum above the parameter. Since each restriction of the differential factors through that of $\bar F$, this puts the fibre in the smooth locus of the projective family.

\begin{cor}\label{cor:trans}
Let $H=(\Gm)^e$, let $m_i$ be integral characters of $H$, and let $f_i:U_i\to\Gm$ be finite maps of smooth connected curves. For $c_i\in\C^\times$ consider
\[
             f_i(x_i)=c_i t^{m_i},\qquad t\in H .
\]
For every nonempty set $I$ of indices, including singletons, and every choice of branch values $\beta_i\in\Gm$ of $f_i$ for $i\in I$, assume that the existence of a common solution to $c_i t^{m_i}=\beta_i$ for $i\in I$ implies linear independence of $(m_i)_{i\in I}$ over $\Q$. Then the fibre over $(c_i)_i$ of the compactified map of Lemma~\ref{lem:blow}, with the torus coordinates taken as additional curve factors, is smooth and satisfies $B$.
\end{cor}
\begin{proof}
Use the product map with coordinates $f_i(x_i)t^{-m_i}$. Its differential in the $x_i$ supplies the unramified rows and the torus differentials supply the remaining independent rows. For a boundary stratum, an $x_i$ at a puncture contributes a nonzero multiple of the $i$-th coordinate vector to the image of the normal torus. Each punctured torus variable contributes its entire column, up to sign. Passing from the normal torus to its orbit quotient does not change that image, since the cone lattice maps to zero. Thus the missing columns of the original torus differential are still available, and the missing curve rows are already supplied. The remaining ramified $x_i$ have actual simultaneous branch values after arbitrary nonzero choices of the missing torus coordinates consistent with the orbit. More explicitly, lift the orbit point to the normal torus and use the leading coefficients there for the punctured torus variables, inverting at infinity. The hypothesis again supplies the rank. Apply the test above and Theorem~\ref{thm:B}.
\end{proof}

\begin{ex}[An interior regular value with a nodal compactified fibre]\label{ex:node}
On $P^3$ set
\[
        F(x,y,z)=\left(\frac{x}{y},
                \frac{1-x}{(1-y)^2}z(1-z)\right),\qquad
                   g=(2,1/4).
\]
This map is dominant. On the fibre, $x=2y$ and with $u=1-2z$ the remaining equation is
\[
                         (1-2y)u^2+y^2=0 .
\]
The only possible singular point away from $1-2y=0$ has $u=y=0$, and no point of the equation has $1-2y=0$. The interior is regular since $y=0$ is excluded. At the boundary $x=y=0$ the order vectors are $(1,0)$ and $(-1,0)$. Every compatible sign subdivision in this orthant has the ray $(1,1)$. Near its open orbit use coordinates $x/y,y,z$. The point $x/y=2$, $y=0$, $z=1/2$ lies in that chart. The fibre has the displayed equation there with nondegenerate quadratic part $u^2+y^2$, hence a node. Further fan subdivisions leave the open orbit of this ray unchanged. The affine fibre here is smooth, whereas its closure has a singularity on the boundary.
\end{ex}

\section{The dimension of quotient fibres for maps from curves}\label{sec:rank}

Let $W=\prod_{i=1}^r U_i$ be a product of smooth connected curves with nonconstant $f_i:U_i\to G$. Put $F=\prod_i f_i$ and allow $\cB=\boxtimes_i\cB_i$ for finite order rank-one systems $\cB_i$. Use \eqref{eq:low} with $m=r$. Choose $x_i^0\in U_i$ and let $G_i$ be the connected subgroup generated by $f_i(U_i)/f_i(x_i^0)$. For $I\subseteq\{1,\ldots,r\}$ set
\[
  W_I=\prod_{i\in I} U_i,\quad F_I=\prod_{i\in I} f_i,\quad
  S_I=\prod_{i\in I}G_i\subseteq G,\quad h_I=\dim S_I.
\]
A product of subgroups means its image in $G$. Put
\[
  \Lambda_I=\pi_1(S_I),\qquad
  L_I=\sum_{i\in I}(f_i)_*\pi_1(U_i)\ \subseteq\ \Lambda_I ,
\]
using translation to identify fundamental groups.

\begin{thm}\label{thm:exact}
Let $P$ be any simple constituent of $P_b$ with Euler characteristic zero. For a presentation \eqref{eq:LMW} put
\[
 I=\{i:G_i\subseteq S,\quad \cB_i\simeq f_i^*\cL_\rho\},\quad
 J=I^c,\quad a=b+|I|-h .
\]
Then
\begin{equation}\label{eq:ineq}
   S=S_I,\qquad W_a H^a(W_I)\ne0,\qquad |I|-h\ge |b|.
\end{equation}
The order of $\rho|_{\pi_1(S)}$ divides
\begin{equation}\label{eq:order}
    \operatorname{lcm}_{i\in I}(\operatorname{ord}\cB_i)\,
                     \exp(\Lambda_I/L_I).
\end{equation}
Here the quotient $\Lambda_I/L_I$ is finite. The assertions allow arbitrary support of $P$.
\end{thm}

\begin{proof}
Take $\rho$ finite by Lemma~\ref{lem:finite}. This does not change $I$ or the order in question. Translate the quotient targets by the appropriate constants coming from $c_I=\prod_{i\in I}f_i(x_i^0)$. We omit the translations until we discuss the fibre. Write
\[
    \cA_j=\cB_j\otimes f_j^*\cL_\rho^{-1},\qquad
    \cA_J=\boxtimes_{j\in J}\cA_j,\qquad
    K_J=R(qF_J)_*\cA_J[|J|].
\]
The target in \eqref{eq:down} is
\[
            R\Gamma(W_I,\C)[a]\otimes K_J.
\]
In zeroth perverse cohomology its K\"unneth summands are
\begin{equation}\label{eq:kunneth}
             H^u(W_I,\C)\otimes\pv H^{a-u}K_J.
\end{equation}

For a general character $\chi$ on $G/S$, each $\cA_j\otimes(qf_j)^*\cL_\chi$ for $j\in J$ is nontrivial. For a constant $qf_j$ this is the definition of $J$. A nonconstant map of a curve to a semi-abelian variety is nonzero on first homology. If its projection to the abelian quotient is nonconstant, that projection extends across the missing points and pulls back some invariant one-form nontrivially. Otherwise the map is into a translate of a torus and some coordinate has a nonzero order at a puncture. A nontrivial rank-one system on a smooth curve has cohomology only in degree one, using duality in the complete case. Thus \eqref{eq:perseq} gives
\[
             \chit(G/S,\pv H^v K_J)=0\qquad(v\ne0).
\]
Every simple factor in those degrees has Euler characteristic zero. Since $P'$ is simple of positive Euler characteristic, the injection of Lemma~\ref{lem:adj} lies in just the term $u=a$ of \eqref{eq:kunneth}.

\subhead{The subgroup}
First suppose all curves are affine. Factor $q=\bar q q_I$, where $q_I:G\to G/S_I$ and $\bar q:G/S_I\to G/S$ has relative dimension $z_0=h-h_I$. Put $K_J^I=R(q_I F_J)_*\cA_J[|J|]$. Then $K_J=R\bar q_*K_J^I$. The counit in \eqref{eq:counit} factors through the counit for $\bar q$ followed by that for $q_I$. On the term detected above the factorization in perverse degree zero is
\begin{align*}
 q^*\bigl(H^a(W_I)\otimes\pv H^0 R\bar q_* K_J^I\bigr)[h]
 &\longrightarrow
 q_I^*\bigl(H^a(W_I)\otimes\pv H^{z_0}K_J^I\bigr)[h_I]\\
 &\longrightarrow \pv H^b RF_*\cA[r].
\end{align*}
We suppress the coefficient field here. The first counit preserves the factor degree $a$ by the projection formula. Equivalently, split $R\Gamma(W_I,\C)$ once over the field and use the same splitting for both quotients. The shift $z_0$ is the difference between the two smooth pullback shifts. The composite on our simple object is injective. The map $q_I F_J$ is affine, since it factors by a closed graph into the projection of a product with an affine variety. Consequently $\pv H^{z_0}K_J^I=0$ if $z_0>0$. This proves $S_I=S$.

For a complete factor remove one point and let $D$ be the product with this coordinate fixed. The Gysin triangle
\[
       K_D[-1](-1)\longrightarrow K\longrightarrow K_{\rm open}
                          \longrightarrow K_D(-1),
      \quad K_D=R(F|_D)_*(\cB|_D)[r-1]
\]
gives exactness at the middle term of
\[
       P_{b-1}(D)(-1)\longrightarrow P_b
                                  \longrightarrow P_b({\rm open})
\]
after taking perverse cohomology and weight $r+b$. Induct on the number of complete factors, for all $b$ simultaneously. Each simple constituent occurs on one side or the other. Puncturing preserves the image lattices and the tests for $I$, since the inclusion surjects on fundamental groups. Fixing a coordinate gives a translation and a constant coefficient line. The subgroup is then already generated by a subset of the original $I$. The empty product contributes no simple object of Euler characteristic zero. This proves $S=S_I$ in all cases.

\subhead{Weights}
On the term $u=a$ of \eqref{eq:kunneth}, the counit restricts to
\begin{equation}\label{eq:term}
       q^*\bigl(H^a(W_I)\otimes\pv H^0 K_J\bigr)[h]
                 \longrightarrow\pv H^b RF_*\cA[r].
\end{equation}
The displayed summand maps into the full zeroth perverse cohomology compatibly with weights. For instance, truncate both $R\Gamma(W_I)[a]$ and $K_J$ in degrees $\le0$ and take degree zero of their external product. Exactness of external product on the hearts gives this summand and its natural map. The image of \eqref{eq:term} contains the chosen twisted simple object. By strictness its restriction to
\begin{equation}\label{eq:pureterm}
      q^*\bigl(W_aH^a(W_I)\otimes P^J_0\bigr)[h],
      \qquad P^J_0=W_{|J|}\pv H^0 K_J
\end{equation}
still contains it, since $a+|J|+h=r+b$. In particular $a\ge0$ and $W_aH^a(W_I)\ne0$.

For $b\le0$ this gives $|I|-h\ge -b$. For $b>0$ take the intermediate extension of $\cB[r]$ on a smooth completion of $W$ projective over $G$, using the rational finite system before taking character spaces. This extension is pure of weight $r$. As in Lemma~\ref{lem:lift}, the projective direct image surjects onto $P_j$ in perverse degree $j$. The same proof applies since the cone bound uses only purity and restriction to the open. Cup product with a relative ample class commutes with restriction and with the character projectors. Relative hard Lefschetz \cite[Th\'eor\`eme~5.3.1]{Sai88} on the projective direct image therefore gives a surjection
\[
                         P_{-b}(-b)\longrightarrow P_b .
\]
The same simple perverse sheaf occurs in $P_{-b}$, with the same presentation and $I$. Applying the preceding result to $-b$ gives $|I|-h\ge b$.

\subhead{The order}
For $S=S_I$, the lattice $L_I$ has finite index in $\Lambda_I$. Indeed sufficiently many translated copies of the curves and their inverses multiply dominantly onto $S$. To see this, iterate the product of the sets $f_i(U_i) f_i(U_i)^{-1}$ for $i\in I$. The irreducible image closures increase, and equality of two consecutive dimensions gives stability under all generators. A dominant map onto a smooth variety has finite-index image on fundamental groups, by taking a generically finite multisection, restricting it to a finite \'etale cover of a dense open, and using surjectivity on fundamental groups from that open. The image on fundamental groups of this product map lies in $L_I$, proving finiteness. On $L_I$ the order of the character divides the least common multiple in \eqref{eq:order} by definition. Multiplication by the exponent of the quotient sends $\Lambda_I$ into $L_I$, which proves the bound.
\end{proof}

\begin{cor}\label{cor:general}
Suppose $F$ is dominant. Put $s=\dim G$, $d=r-s$. With constant coefficients, for general $g$ and $0\le k<d$ the correspondences described in the introduction span $W_kH^k(V_g)$, with dimensions as in \eqref{eq:boundintro}. For each constituent one need lift only the factors in $J$, by a cyclic isogeny of order dividing $\exp(\Lambda_I/L_I)$. If the $I$-curves are punctured rational curves then $a=0$ and $e=k$.
\end{cor}
\begin{proof}
For general $\chi$, each $f_i^*\cL_\chi$ is nontrivial, so \eqref{eq:perseq} and K\"unneth show that every summand of $P_{k-d}$ has Euler characteristic zero. At a general parameter the constituents with proper support restrict to zero. The quotient fibre in Proposition~\ref{prop:generic} for $S_I$ is
\[
           W_I\times (qF_J)^{-1}\bigl(q(g/c_I)\bigr).
\]
The second factor has dimension $e=|J|-s+h=k-a$. The twist on $W_I$ is trivial. In the restriction to a general parameter, the injection of Lemma~\ref{lem:adj} is in the summand with factor degree $a$ by \eqref{eq:kunneth}, since ordinary cohomology on the dense smooth open agrees with the corresponding shifted perverse degree there. Thus the maps from the quotient fibre use $W_a H^a(W_I)$ and the lowest weight in middle degree $e$ of the remaining fibre with coefficients in $\cA_J$. As in Proposition~\ref{prop:generic} the latter classes lift from a smooth projective compactification after taking the covers. The factor $W_a H^a(W_I)$ is supplied by the completed curves. For punctured rational curves it vanishes unless $a=0$. The order bound and the triviality on $I$ follow from Theorem~\ref{thm:exact}.
\end{proof}
\begin{ex}[A sharp order over an elliptic curve]\label{ex:order}
Let $E$ be elliptic and $f:C\to E$ a ramified double cover from a smooth connected projective curve. Consider
\[
    F:C\times E\times E\to E,\qquad
             (x,y,z)\longmapsto f(x)+[n](y+z),\qquad n\ge2 .
\]
The image of $\pi_1(C)$ in $\pi_1(E)$ is all of it. Otherwise $f$ factors through an \'etale isogeny of degree at least two, contradicting ramification by the degree formula. Writing $w=y+z$ exhibits each fibre as $E$ times a connected \'etale $E[n]$-cover of $C$. After pulling the parameter back by $[n]$ the family becomes a product by translation of $w$.

Every nontrivial deck character occurs in $H^1$ of the curve cover, since its nontrivial rank-one system on $C$ has first cohomology of dimension $2g(C)-2>0$. For a character of order $n$ one has $I=\{2,3\}$ and $L_I=n\pi_1(E)$. Thus $\exp(\Lambda_I/L_I)=n$ is attained even with saturated total lattice. For $n=2$ all three nontrivial characters of $E[2]$ occur. Their common kernel in $\pi_1(E)$ is $2\pi_1(E)$, with noncyclic quotient. No single cyclic isogeny trivializes them all on $C$.
\end{ex}

\begin{ex}[A genus-one quotient detected by a cyclic cover]\label{ex:punctures}
Write $a(x)=x(1-x)$ and take on $P^3$
\[
             a(x_1)a(x_2)^3 a(x_3)^3=g\ne0 .
\]
The general fibre is smooth and connected. Over the last two coordinates the quadratic in $x_1$ has discriminant $1-4g/(a(x_2)a(x_3))^3$ with an odd pole at $x_2=0$. The projection
\[
   (x_1,x_2,x_3)\mapsto(x_1,z),\qquad
           z=a(x_2)a(x_3),\qquad z^3=g/a(x_1)
\]
dominates a curve of genus one after compactification, by Riemann--Hurwitz at the three punctures. It contributes a nonzero $W_1H^1$ by pullback and trace on a multisection. The original three compact curves are rational, and every nonempty subset generates the full target. Thus using only their untwisted compact cohomology and the corresponding quotient fibres would miss this class. The index $[\Z:L_{\{2,3\}}]=3$ gives precisely the needed cover of the first factor. The joint lattice is $\Z$.
\end{ex}

\section{Costalks at a prescribed parameter}\label{sec:special}
\subsection{The map to the fibre}
Let $F:W\to G$ be dominant, $W$ smooth of pure dimension $m$, $s=\dim G$ and $d=m-s$. For $t\in G$ put $W_t=F^{-1}(t)$ and take any nonempty open $V$ of the locus of $W_t$ where $dF$ is surjective. Cohomology of the fibre is taken on its underlying reduced space. Use \eqref{eq:low} and write $i_t$ for the inclusion of the point in $G$. Set
\[
                    \ell=s+k-d,\qquad k\in\Z .
\]
There is a natural surjection
\begin{equation}\label{eq:bottom}
        \Gr^W_{m+\ell}H^\ell(i_t^!K)(s)
                    \longrightarrow W_kH^k(V,\cB).
\end{equation}
Indeed, writing $i:W_t\to W$, we have $i_t^!RF_*=R\Gamma(W_t,i^!(-))$ by duality and base change for $RF_!$ \cite[(4.4.3)]{Sai90}. For constant coefficients smooth duality on $W$ \cite[(4.5.12)--(4.5.18)]{Sai90} gives
\begin{equation}\label{eq:bm}
         H^\ell(i_t^!K)=H_{m-\ell}^{\BM}(W_t)(-m),
                    \qquad m-\ell=2d-k .
\end{equation}
Restriction to $V$ and smooth duality there give the map to $H^k(V)(-s)$. The next term in Borel--Moore localization, before the twist, has degree $2d-k-1$ on $W_t\setminus V$ and weights at least $1-2d+k$. Strictness proves surjectivity on the indicated weight. For a local system of finite order apply this argument to the cover. Nothing about the dimensions of the omitted components is used.

\subsection{Constituents of Euler characteristic zero}
Return to the product of nonconstant curve maps in Section~\ref{sec:rank}, now with $m=r$ and $F$ dominant. Fix $0\le k<d$. For each constituent of Euler characteristic zero in Theorem~\ref{thm:exact} choose the finite character of Lemma~\ref{lem:finite} and write
\[
  y=q(t/c_I),\qquad
  Z_y=\{x_J\in(qF_J)^{-1}(y):d(qF_J)_{x_J}\text{ is onto}\},\quad
  e=\dim Z_y=d+b-a .
\]
The projection of $V$ lands in $Z_y$, since the $I$-differentials die in the quotient. The coefficient on $W_I$ is trivial after the twist by $F^*\cL_\rho^{-1}$. On $V$ the remaining coefficient $\cA_J$ pulls back to $\cB$, up to the constant line over $t$.

\begin{thm}\label{thm:special}
For suitable choices of the lifts in Lemma~\ref{lem:lift}, the following spaces together span $W_kH^k(V,\cB)$.
\begin{enumerate}
\item For the simple constituents of Euler characteristic zero, take the images under restriction along $V\to W_I\times Z_y$ of
\begin{equation}\label{eq:source}
     W_aH^a(W_I)\otimes W_{k-a}H^{k-a}(Z_y,\cA_J).
\end{equation}
One needs only indices satisfying
\begin{equation}\label{eq:ranges}
 k-d\le b\le\ell-h,\qquad
  2\max(b,0)\le a\le k,\qquad 0\le k-a\le e\le d-|b|.
\end{equation}
\item Let $P^+_0$ be the sum of the simple summands of $P_0$ with positive Euler characteristic. Take the image in \eqref{eq:bottom} supplied by
\begin{equation}\label{eq:plus}
             \Gr^W_{r+\ell}H^\ell(i_t^!P^+_0)(s).
\end{equation}
\end{enumerate}
The maps in \textup{(i)} are realized on character spaces of finite covers by restrictions and traces of rational graph correspondences. In the case $e=d$ one has $a=b=0$ and the target dimension drops by $h>0$.
\end{thm}

\begin{proof}
First, $\pv H^bK$ has only constituents of Euler characteristic zero when $b\ne0$. Indeed the generic twist on every curve is nontrivial, so the total twisted cohomology is concentrated in degree $r$, possibly zero. Apply \eqref{eq:perseq}.

\subhead{Choosing the lifts}
For each constituent of Euler characteristic zero use the smaller pure source in \eqref{eq:pureterm}, restoring the twist by $\cL_\rho$. Its image in $P_b$ contains that constituent. As in Lemma~\ref{lem:pos} the resulting sources have Euler characteristic zero and their joint image has a pure complement, equal to $P^+_0$ for $b=0$ and zero otherwise.

Lift $W_a H^a(W_I)$ to $R\Gamma(W_I)[a]$ by a smooth projective completion and a splitting on its cohomology, as in Lemma~\ref{lem:lift} for the map to a point. Lift $P_0^J$ to $K_J$ by that lemma. Tensor these lifts, apply $q^*[h]$, use the counit and restore the twist. This gives a morphism from the retwisted source of \eqref{eq:pureterm} to $K[b]$ inducing the required map on zeroth perverse cohomology.
Split the surjection onto the sum of the pure images, and use the resulting lift there. On a pure complement use Lemma~\ref{lem:lift}. This produces the lifts used in \eqref{eq:costspan}. In particular we can control the factor degree before taking the costalk. An arbitrary lift with the same map on perverse cohomology could differ by contributions from lower perverse degrees.

\subhead{Restriction with supports}
Ignoring constant lines, the summand \eqref{eq:pureterm} contributes before the common twist by $s$ from
\[
 W_aH^a(W_I)\otimes H^{\ell-b-h}(i_y^!P_0^J)(-h),\qquad
             \ell-b-h=(s-h)+(k-a)-e.
\]
Here $q^!=q^*[2h](h)$ and $i_t^!q^!=i_{qt}^!$, whence $i_t^!q^*[h]=i_{qt}^![-h](-h)$ before translating by $q(c_I)$. Apply the lift to $K_J$ and restrict as in \eqref{eq:bottom} on $Z_y$, now in degree $k-a$. This maps into the second factor of \eqref{eq:source} with twist $-(s-h)$, on the lowest weights.

To see the last restriction explicitly, first restrict to the open where $qF$ is smooth and then to the open where $F$ is smooth. These restrictions commute with the counit by naturality. On the first open the fibre over $qt$ is $W_I\times Z_y$. The map on cohomology with supports from the counit $q^*Rq_*\to1$ cups with the orientation class of $t$ in $q^{-1}(qt)$ after pullback. Indeed in local product coordinates for $q$, the point costalk of the pullback is the tensor product of the base costalk with the relative cohomology of the normal ball of real dimension $2h$ modulo its punctured ball. The counit pulls back the latter orientation class along $F$. The Thom class for the first $s-h$ coordinates times that for the last $h$ coordinates is the Thom class for the fibre of $F$. After the two purity identifications this is ordinary restriction from $W_I\times Z_y$ to $V$. This calculation is made on the submersive opens, so excess dimensions elsewhere do not enter it.

On a smooth base of dimension $s-h$, point costalks of perverse sheaves can occur only in degrees $0,\ldots,s-h$. Thus $0\le\ell-b-h\le s-h$. With Theorem~\ref{thm:exact}, $e=d+b-a$ and the vanishing of \eqref{eq:source} when $a>k$, this gives \eqref{eq:ranges}. In particular $e=d$ requires $a=b=0$. Lemma~\ref{lem:lift} and \eqref{eq:bottom} now give the span.

\subhead{Correspondences}
Take a finite \'etale cover $\widehat V\to V$ trivializing $\cB$ on $V$, and a finite \'etale cover $\widehat Z\to Z_y$ obtained by trivializing the $\cA_j$ on the individual curves. Their fibre product over $Z_y$ is finite \'etale over $\widehat V$ and maps to $W_I\times\widehat Z$. Choose a smooth projective completion of each factor of the latter product. On every connected component of the fibre product the coefficient identifications differ by scalars. Restriction to that component followed by finite trace is given by a graph correspondence as in Section~\ref{sec:cycles}. The completed product has dimension $|I|+e=d+h$, whereas $e$ counts only the quotient fibre on $J$. These graph correspondences, combined on the character spaces, give \eqref{eq:source}. This proves the last assertion.
\end{proof}

\begin{prop}\label{prop:strict}
In Theorem~\ref{thm:special} assume $B$ for smooth projective varieties of dimension $<d$. If $s\le d-k$, the images in part~\textup{(i)} are supplied by correspondences from smooth projective $k$-folds. If $s<d-k$, then $\cD^k(V)=0$. Both assertions hold on the corresponding character spaces for the finite-order rank-one systems on $W$.
\end{prop}
\begin{proof}
For a finite-order rank-one local system, test the span on the character space of a finite abelian cover trivializing the given system, after extending scalars. Deck transformations preserve the span of correspondences. Different choices can be compared on a common finite \'etale cover by pullback and trace.

If $s\le d-k$, then $\ell\le0$. By \eqref{eq:ranges} each contributing term of \textup{(i)} has
\[
             b\le\ell-h<0,\qquad e\le d-|b|<d .
\]
The product of the completed $I$-curves and the completion of the covered $Z_y$ thus satisfies $B$. Its dimension is $d+h$. Apply the complete-intersection argument of Proposition~\ref{prop:criterion} to this product and compose with the preceding graph correspondences. If $s<d-k$, the term in \eqref{eq:plus} vanishes by perverse cosupport.
\end{proof}
\section{Multiplicative equations on three-punctured lines}\label{sec:positive}

Take $W=P^r$, $T=\Gm^s$ with $s>0$, and let $F$ be the map in \eqref{eq:product}, allowing a fixed translation. For each $i$ suppose that $f_i(x_i)=x_i^{A_i}(1-x_i)^{B_i}$ is nonconstant. Its three order vectors are
\begin{equation}\label{eq:three}
           v_{i1}=A_i,\qquad v_{i2}=B_i,\qquad
                              v_{i3}=-A_i-B_i .
\end{equation}
We continue to allow a finite order coefficient $\cB=\boxtimes_i\cB_i$.

\begin{prop}\label{prop:one}
Across all the $\pv H^b K$ there is exactly one simple composition factor of positive Euler characteristic. It has multiplicity one, Euler characteristic one, and occurs in perverse degree zero. It lies in $P_0$ if and only if at every puncture with order vector zero the corresponding $\cB_i$ has nontrivial monodromy. When it lies in $P_0$ we denote it by $P_\star$.
\end{prop}
\begin{proof}
For general $\chi$ every $\cB_i\otimes f_i^*\cL_\chi$ is nontrivial. Its only cohomology is a line in degree one, since $\chit(P)=-1$. Consequently
\begin{equation}\label{eq:one}
     \chit(T,\pv H^b K)=
          \begin{cases}1& b=0,\\0& b\ne0\end{cases}
\end{equation}
by \eqref{eq:perseq}. This proves uniqueness, degree and multiplicity.

Suppose first that the condition on the punctures holds. At a general character the monodromy around every coordinate boundary component is nontrivial. Extension by zero to $(\PP^1)^r$ then agrees with derived ordinary direct image, by the cohomology of a punctured polydisc. Thus
\[
  H_c^r(W,\cB\otimes F^*\cL_\chi)
      \longrightarrow H^r(W,\cB\otimes F^*\cL_\chi)
\]
is an isomorphism of lines. This map factors through the map on ordinary cohomology over $T$ induced by $RF_!\cB[r]\to RF_*\cB[r]$ after twisting. Apply generic vanishing also to the perverse kernel, image and cokernel in degree zero. We see that the perverse image has positive Euler characteristic. It is pure of weight $r$, since the perverse source has weights $\le r$ and the target has weights $\ge r$. It thus contains the unique positive constituent.

If the condition fails, restore a puncture with order vector zero and monodromy one. The map and coefficient extend to the enlarged product. The restored factor is $\Gm$, its map a translate of a nonconstant homomorphism. Its generic twisted cohomology vanishes. Every perverse constituent of the enlarged direct image has Euler characteristic zero by \eqref{eq:perseq}. The enlarged direct image surjects on the lowest weights for the original one, by the cone argument of Lemma~\ref{lem:lift} at the restored divisor. This proves the assertion.
\end{proof}

\begin{cor}\label{cor:limits}
Suppose $F$ is dominant, $d=r-s$, and $V$ is a nonempty open of the submersive locus at $t$. Let $0\le k<d$.
\begin{enumerate}
 \item All terms of Theorem~\ref{thm:special}\textup{(i)} have $a=0$, $|I|=h-b$ and $e=d+b$. If $b=0$, this reduces the target dimension while preserving the fibre dimension and degree.
 \item A nonzero term in \eqref{eq:plus} requires $s\ge d-k$. More precisely, on a stratum of dimension $j$ adapted to $P_\star$ one needs $j\le s+k-d$. The inequality is strict on a stratum of dimension smaller than that of the support.
\end{enumerate}
\end{cor}
\begin{proof}
For $a>0$ the group $H^a(P^{|I|})$ is pure of weight $2a$, so $W_aH^a(P^{|I|})=0$. This gives \textup{(i)} by \eqref{eq:ineq}. For \textup{(ii)}, use the perverse cosupport condition and the strict cosupport condition for intermediate extension. On a stratum of dimension $j$ the first possible degree of the point costalk is $j$, and for a proper lower-dimensional stratum of the support it is at least $j+1$.
\end{proof}

At $s=d-k$ the only possible positive contribution has $\ell=0$. A simple perverse sheaf with a nonzero zeroth costalk at $t$ admits a nonzero map from the skyscraper at $t$, hence is that skyscraper. We next give a cycle for this case and a related construction for positive-dimensional supports.
\section{Correspondences from partitions of the coordinates}\label{sec:circuit}

We use two operations on hyperplane complements. On the labels of Fermat characters these are the operations $\#$ and $\star$ of Shioda \cite[Theorem~II and (2.10)--(2.14)]{Shioda}. The first comes from the rational map of Shioda and Katsura \cite[Lemma~1.1 and added note on p.~115]{SK}. For the second see the line correspondence of Ran \cite[\S4, Proposition~4.6 and Corollary~4.7]{Ran}. For related identities of Fermat motives, including cancellation of an inverse pair, see Otsubo and Yamazaki \cite[Proposition~4.11\textup{(ii)--(iii)}]{OY}. We perform the operations over the parameter torus. The support of the resulting morphism bounds the dimension of the sources of correspondences on a prescribed fibre.

\subsection{Rank-one systems on a hyperplane complement}
For $n\ge2$ let $Q_n$ be as in the introduction, with $Q_2$ a point. It has dimension $n-2$. Use homogeneous coordinates and a map to a torus
\[
          [z_1:\dots:z_n]\longmapsto c\prod_{i=1}^n z_i^{v_i},
       \qquad \sum_{i=1}^n v_i=0.
\]
For $n\ge3$ the meridians of the coordinate hyperplanes map to $v_i$ on fundamental groups. When $n=3$ put $x=-z_1/z_3$, so $1-x=-z_2/z_3$.

\begin{lem}\label{lem:hattori}
Suppose $n\ge3$ and $L$ is a nontrivial rank-one system on $Q_n$ induced by a character of $\mathbb T_n$. Then $H^*(Q_n,L)$ is a line in degree $n-2$. With trivial coefficients $H^j(Q_n)$ is pure of weight $2j$. If $L$ has finite order and all its coordinate monodromies are nontrivial, its line is pure of weight $n-2$.
\end{lem}
\begin{proof}
The topological assertion is the calculation of Hattori and Kimura \cite[Theorem~3.1, Proposition~4.1 and Corollary~4.2]{HK} in the case of dimension greater than one. We include the argument with weights. For $Q_3$ use the three-punctured line. If all the coordinate monodromies are nontrivial, extension by zero agrees with ordinary derived direct image on the projective hyperplane, since the boundary has simple normal crossings. Hence compactly supported and ordinary cohomology agree. Affine vanishing and duality force concentration in degree $n-2$, and the signed Euler characteristic is one by inclusion-exclusion of the $n$ hyperplanes in general position. For a system of finite order, the upper and lower bounds for weights give purity.

If a coordinate monodromy is trivial, restore that hyperplane. The enlarged open is a torus, the system extends across the hyperplane and stays nontrivial, and the torus cohomology vanishes. For $n\ge4$ the restored divisor inside this torus is $Q_{n-1}$ and its restricted system is still nontrivial, as seen on the remaining meridians. The Gysin sequence gives the assertion by induction. For trivial coefficients the same sequence puts $H^j(Q_n)$ between subquotients of the cohomology of the torus in degree $j$ and of $H^{j-1}(Q_{n-1})(-1)$, both pure of weight $2j$. This proves the weight statement.
\end{proof}

\subsection{Two operations on the coordinates}
Suppose all order vectors on the factors $Q_n$ under consideration are nonzero. For a general finite order character $\chi$ on $T$ we use the induced rank-one system on each product of the $Q_n$. Here and below a general finite order character means any torsion point of the character torus in a specified nonempty Zariski open. Such points are Zariski dense. In the next two operations one takes an open on which all the finitely many required monodromies are nontrivial.

\begin{lem}\label{lem:join}
The following maps induce isomorphisms of the twisted cohomology lines of Lemma~\ref{lem:hattori}, including the indicated shifts and twists.
\begin{enumerate}
\item In two factors $Q_p,Q_q$ with $p,q\ge3$, choose entries with vectors $v,-v$. Scale the representatives so the entries are opposite and delete both entries. This identifies $Q_p\times Q_q$ with an open of $Q_{p+q-2}$. Restriction from the latter induces the isomorphism.
\item Partition the entries in $Q_n$ into two nonempty sets $A,B$ such that $\sum_{i\in A}v_i=0$. Put $p=|A|$, $q=|B|$. The divisor
\[
        L=\Bigl\{\sum_{i\in A}z_i=0\Bigr\}\ \subset Q_n
\]
projects smoothly to $Q_p\times Q_q$ by forgetting the relative scaling. Pullback to $L$ followed by Gysin to $Q_n$ gives the isomorphism from the line in degree $n-4$, twisted by $(-1)$, to the line in degree $n-2$.
\end{enumerate}
\end{lem}

\begin{proof}
In \textup{(i)} the remaining entries have sum zero and the sum of the first group is nonzero. The latter sum determines the deleted entries, with their signs. The torus map is unchanged up to a fixed translation, since the paired entries cancel. On the complementary divisor the two groups have sum zero separately. It is a $\Gm$-bundle over $Q_{p-1}\times Q_{q-1}$. The relative scaling has vector $\pm v$, so its twisted cohomology vanishes. This follows also by trivializing the bundle by setting one specified entry in each group equal to one. The Gysin sequence gives the first assertion.

For \textup{(ii)} one has $p,q\ge2$, and the coefficient on $L$ is pulled back from the product because each group has total vector zero. The $\Gm$-bundle is again trivial. The degree $n-4$ cohomology of $L$ comes entirely from $Q_p\times Q_q$, by Lemma~\ref{lem:hattori} and the point convention. On the complement of $L$, adding a last coordinate equal to the negative of the sum in each group gives
\[
               Q_n\setminus L\simeq Q_{p+1}\times Q_{q+1}.
\]
The inverse scales the two added entries to opposite values and deletes them. Each added coordinate has order vector zero. Restoring it gives a torus with a nontrivial system. The Gysin sequence as in Lemma~\ref{lem:hattori} identifies the degree $p-1$ cohomology on $Q_{p+1}$ with the degree $p-2$ line on $Q_p$ twisted by $(-1)$, including $p=2$. The analogous assertion holds for $q$.

Consequently in degree $n-2$ the line on $Q_n\setminus L$ has weight $p+q=n$, whereas the line on $Q_n$ has weight $n-2$. The restriction is zero by strictness. The Gysin map from $L$ is therefore onto, proving the assertion.
\end{proof}
\subsection{A correspondence over the parameter torus}
Fix $n_i\ge3$ and vectors $v_{ij}\in\Z^s$ with $\sum_j v_{ij}=0$ for each $i$. Put
\begin{equation}\label{eq:block}
 W=\prod_{i=1}^b Q_{n_i},\qquad r=\sum_i(n_i-2),\qquad
 F(z)=\lambda\prod_{i,j} z_{ij}^{v_{ij}}\in T=\Gm^s,\qquad\lambda\in T .
\end{equation}
Use constant coefficients and assume each factor map is nonconstant. Proposition~\ref{prop:one} remains valid, with the condition for $P_\star$ to lie in $P_0$ now that every $v_{ij}$ be nonzero. Indeed Lemma~\ref{lem:hattori} gives \eqref{eq:one}. For nonzero orders use the product of the projective hyperplanes as the normal crossings compactification in the same proof. For a zero order, restoring that hyperplane gives a torus factor with vanishing cohomology at a general twist.

Assume henceforth in this section that every $v_{ij}\ne0$. By Lemma~\ref{lem:pos}, $P_\star$ underlies a rational pure summand of $P_0$. This applies also to the maps obtained below after omitting any point factors. Make a graph whose vertices are the blocks, with one half-edge labelled $v_{ij}$ for each entry. Join some of the half-edges in pairs with opposite labels, each used at most once, so that the chosen edges form a forest. Include isolated vertices as trees. For each tree $B$, put
\[
             M_B=2+\sum_{i\in B}(n_i-2).
\]
Exactly $M_B$ entries remain unused on $B$. Choose a partition of them into $g_B$ nonempty parts, the sum of the vectors in each part being zero. In particular each part has size at least two. Set
\[
                            c=\sum_B(g_B-1).
\]
\begin{thm}\label{thm:circuits}
Suppose $F$ is dominant, $d=r-s$ and $V$ is as in Section~\ref{sec:special}. For any such forest and partitions, the lift of $P_\star$ can be chosen so that the image of
\[
      \Gr^W_{r+\ell}H^\ell(i_t^!P_\star)(s)\longrightarrow W_kH^k(V),
      \qquad \ell=s+k-d ,
\]
is contained in the sum of images of algebraic correspondences from
\begin{equation}\label{eq:circuitbound}
       H^{k-2a}(D)(-a),\qquad D\text{ smooth projective},\qquad
        e=\dim D\le d-c,\qquad a=d-c-e .
\end{equation}
If $c>d$ the contribution is zero. This conclusion applies to the submersive open even when the rest of the fibre has components of excess dimension.
\end{thm}

\begin{proof}
\subhead{The incidence variety}
Apply Lemma~\ref{lem:join}\textup{(i)} along the edges, in any order. Every edge joins two different components at the time it is used. This identifies $W$ with an open of $\prod_B Q_{M_B}$, keeping the nonvanishing conditions on all previously deleted coordinates. On $Q_{M_B}$ impose the equation that the coordinates in each part sum to zero. The equations are independent except for their total sum. The resulting closed subvariety is smooth and maps to the product of the $Q_{|A|}$ for the parts $A$ by taking projective coordinates separately. The fibres are tori of dimension $g_B-1$ given by relative scalings. The bundle is trivial since a specified entry in each part can be set equal to one. It meets the required open. Indeed, taking every entry equal to the pairing of its vector with a general integral covector gives a point satisfying the new equations as well as all nonvanishing conditions.

Intersecting with $W$ gives
\begin{equation}\label{eq:circuitdiagram}
      W \ \xleftarrow{\ j\ }\ L\
      \xrightarrow{\ p\ }\ Y,\qquad
      F j=g p,\qquad g:Y\to T .
\end{equation}
Here $j$ is the inclusion of a smooth closed subvariety of codimension $c$, $p$ is smooth of relative dimension $c$, and $Y$ is a product of the $Q_{|A|}$ over all trees and parts, of dimension $r-2c$. The map $g$ uses the remaining order vectors and a constant translation accounting for signs. It may have image smaller than $T$.

\subhead{Detecting the simple summand}
Pullback by $p$ followed by Gysin for $j$ gives a morphism
\begin{equation}\label{eq:gysin}
           Rg_*\Q_Y[r-2c](-c)\longrightarrow RF_*\Q_W[r]=K .
\end{equation}
After a general torsion twist, its map on zeroth hypercohomology is nonzero. In fact it is the composition of the isomorphisms of Lemma~\ref{lem:join}, first separating the parts one at a time by \textup{(ii)}, then restricting to the forest open by \textup{(i)}, and using K\"unneth over the trees. In a succession of these operations the pullback of a closed immersion by a smooth projection carries the pulled-back Gysin map. The formula follows by smooth base change applied to the counit $j_*j^!\to\id$. It also applies to open immersions. Thus the composite is the Gysin map of the resulting incidence variety following pullback along $p$.

Generic vanishing, applied also to the perverse kernel, image and cokernel in degree zero, shows that the perverse image in that degree has positive Euler characteristic. By the extension of Proposition~\ref{prop:one} to \eqref{eq:block}, the unique positive constituent of the target is in $P_0$. All constituents of the quotient by $P_0$ have Euler characteristic zero. Thus the intersection of the image with $P_0$ contains $P_\star$. The source complex has weights $\ge r$. By strictness the intersection is the image from its perverse weight $r$ in degree zero. Split on the pure objects and apply Lemma~\ref{lem:lift} to $g$, with the indicated twist. This furnishes a lift on $P_\star$ through \eqref{eq:gysin}. For $W=P^r$ one may retain the lifts used in Theorem~\ref{thm:special} on the remaining summands. In fact the positive summand for $g$, with the twist $(-c)$, maps isomorphically onto $P_\star$. Indeed, after discarding point factors every remaining block still has nonzero orders. If all factors are points, the direct image is the skyscraper at $g(Y)$.

\subhead{Restriction to the parameter}
Write $Y_t=g^{-1}(t)$ and $L_t=(Fj)^{-1}(t)$. By \eqref{eq:bm}, the effect of \eqref{eq:gysin} on the point costalk followed by restriction to $V$ is, with Tate twists suppressed,
\begin{equation}\label{eq:bmgysin}
 H^{\BM}_{2d-k-2c}(Y_t)
 \xrightarrow{\,p^*\,} H^{\BM}_{2d-k}(L_t)
 \xrightarrow{\,j_*\,} H^{\BM}_{2d-k}(W_t)
 \longrightarrow H^{\BM}_{2d-k}(V).
\end{equation}
Indeed, under duality the Gysin morphism for a closed immersion of smooth varieties becomes the proper map on dualizing complexes. Smooth pullback is identified by relative purity with the degree-$2c$ pullback on Borel--Moore homology. These identifications commute with passage to the fibre by proper base change for $j$ and smooth base change for $p$.

Let $L_t^\circ=j^{-1}(V)$ and $Y_t^\circ=p(L_t^\circ)$. The latter is open in $Y_t$ since $p$ is smooth. The map \eqref{eq:bmgysin} factors through restriction to these opens. The variety $L_t^\circ$ is closed in $V$ and smooth over $Y_t^\circ$ of relative dimension $c$. Consequently every component of $Y_t^\circ$ has dimension at most $d-c$.

\subhead{Making the correspondences}
Set $l=2d-k-2c$. We need only weight $-l$ on $H_l^{\BM}(Y_t^\circ)$, by the weight chosen in \eqref{eq:plus} and the twist in \eqref{eq:gysin}. As in Lemma~\ref{lem:graphs}, this weight is supplied by smooth projective resolutions $D$ of the closures of smooth strata in a projective completion of $Y_t^\circ$. Use a closed filtration and choose each resolution to be an isomorphism over its stratum. If $e=\dim D$, the resulting group on $D$ is $H^{2e-l}(D)$ up to twist.

To identify the cycle, let $D^\circ$ be the inverse image of $Y_t^\circ$ in $D$. Consider the composite
\[
                 D^\circ\times_{Y_t^\circ}L_t^\circ
                       \longrightarrow L_t^\circ\hookrightarrow V .
\]
It is proper by base change from $D^\circ\to Y_t^\circ$ followed by a closed immersion. The incidence variety has dimension $e+c$ and maps to $D\times V$. Its pushforward cycle acts by the required map, by smooth base change and the projection formula. Here $2e-l=k-2(d-c-e)$ and the codimension in $D\times V$ is $d-c=e+(d-c-e)$. This gives exactly \eqref{eq:circuitbound}.
\end{proof}

A circuit of opposite pairs gives $c\ge1$. Take a cycle with distinct vertices, allowing a loop or two parallel edges. Retain all but one of its edges in the forest. The last two entries form a part and the remaining entries on that tree give another. In fact $M_B\ge4$, since a loop at a trivalent vertex would force a zero label. Several vertex-disjoint circuits give at least as many units in $c$. More generally, in a connected graph of pairs use a spanning tree. Each unused edge gives a separate part, and any unpaired entries together give one more part if present.

\begin{cor}\label{cor:three}
Suppose $W=P^r$, $F$ is dominant, $d=3$, the order vectors are nonzero, and opposite pairs form at least one circuit. Assume
\[
  0<\dim S_I<s\quad\Longrightarrow\quad |I|\ne \dim S_I
                    \qquad\text{for every subset }I .
\]
Then every smooth projective compactification of any nonempty open $V$ of the submersive locus of a fibre satisfies $B$.
\end{cor}
\begin{proof}
The contribution of $P_\star$ comes from varieties of dimension at most two. In Theorem~\ref{thm:special}\textup{(i)} we have $a=0$ and $W_I$ is connected. We may thus project away $W_I$ in the graph construction. For $e<3$ the resulting sources have dimension at most two. If $e=3$, we would have $b=0$ and $|I|=\dim S_I$, forcing $S_I=T$. But then \eqref{eq:ranges} gives $0\le\ell-s=k-3<0$. This gives the interior span in every required degree. The boundary of any such compactification is also handled by varieties of dimension at most two, using Lemma~\ref{lem:graphs}.
\end{proof}

\begin{ex}\label{ex:k23}
We compute a class contributed by $P_\star$ even on a smooth open fibre. Take $T=\Gm^2$ and let
\[
 u=((1,0),(0,1),(-1,-1)),\qquad w=((2,3),(3,5),(-5,-8)),\qquad v_i=u_i-w_i .
\]
On five copies of $Q_3$ take the lists $u$, $-v$, $(-u_i,v_i,w_i)$ for $1\le i\le3$, with $\lambda=1$. Each triple spans rank two. The matched entries form the complete bipartite graph $K_{2,3}$. After merging a spanning tree we take the two unused pairs and the triple $w$ as parts. Then $c=2$ and the resulting map
\[
      g:Q_3\longrightarrow T,\qquad g(y)=\prod_i y_i^{w_i}
\]
is a closed immersion, since $\det(w_1,w_2)=1$. The translation from all the pairs is trivial since $\sum u_i=\sum v_i=0$. The construction gives $P_\star=g_*\Q_{Q_3}[1](-2)$.

Let $V_t$ be the whole submersive locus of the fibre. For each triple the logarithmic tangent direction varies because the first two vectors are independent. For each pair of factors the image of the submersive locus contains a dense open of $T$. Fix the fifth coordinate and use two disjoint pairs. Their two opens multiply to all of $T$, so $V_t\ne\varnothing$ for every $t$. We claim
\[
   W_1H^1(V_t)=0,\qquad W_2H^2(V_t)\simeq
   \begin{cases}
    \Q(-1)&t\in g(Q_3),\\
    0&t\notin g(Q_3).
   \end{cases}
\]
Indeed, in \eqref{eq:source} we have $h=s=2$, $b=k-d$ and $|I|=5-k\ge3$. Any three lists generate $\Z^2$, since they include the first list or two distinct $u_i$ up to sign. Thus $\rho$ is trivial, forcing $|I|=5$ by the definition of $I$, a contradiction for $k=1,2$. The only possible contribution is from the degree-one costalk of $P_\star$ when $k=2$.

It remains to check that this line survives. Write $M_0=\pv H^0K$. Since $F$ is affine, the lift composed with $K\to M_0$ induces the inclusion of $P_\star$. The quotient $M_0/P_\star$ has no punctual constituent, so its zeroth costalk vanishes. Hence $H^1(i_t^!P_\star)$ injects into $H^1(i_t^!K)$. At a critical point some nonzero covector $\xi$ kills the logarithmic differential. On each triple the coordinates must be proportional to the evaluations of its vectors on $\xi$, by the equation of the tangent hyperplane. Its parameter is then $g([\pair{w_i,\xi}]_i)$, which determines $[\xi]$. Thus there is at most one critical point per fibre. Removing it preserves $H_4^{\BM}$, so \eqref{eq:bmgysin} supplies the line by the divisor $L_t\cap V_t$. For $t=g([3:5:-8])$ the required covector annihilates $u_1$, making such a point impossible. This entire open fibre is smooth.
\end{ex}
\section{Point support and opposite pairs of exponents}\label{sec:graphs}

We use \eqref{eq:block} with constant coefficients. For the corrected classification of irreducible holonomic $\mathcal D$-modules of Euler characteristic one on a torus, see Loeser and Sabbah \cite[Th\'eor\`eme~2 and Remarque~1]{LS2} and their description of the group of rank-one difference systems \cite[Proposition~1.1.4]{LS1}. The use of Hodge types to recover the linear forms in hypergeometric data goes back to Terasoma \cite[Proposition~8.1, Proposition~9.1\textup{(1)} and Lemma~9.2]{Tera}. His reconstruction theorem treats primitive reduced non-divisorial data. Here the shifts are zero, and a direct Fourier calculation handles nonprimitive vectors with their multiplicities. The converse will give a cycle with specified support.

\begin{thm}\label{thm:point}
Assume all factors map nonconstantly. The lowest perverse weight $P_0$ contains a skyscraper summand if and only if all order vectors $v_{ij}$ are nonzero and their multiset admits a partition into pairs $v,-v$. In this case $r$ is even. For each such pairing there is a smooth closed subvariety $L\subset W$ of dimension $r/2$ mapping to a single point $t_\star$, and its supported Gysin class gives a lift of the skyscraper summand
\begin{equation}\label{eq:delta}
          \delta_{t_\star}(-r/2)\longrightarrow RF_*\Q_W[r].
\end{equation}
Here $\delta_t$ is the rank-one skyscraper at $t$. The point is independent of the pairing. If $F$ is dominant and $k=d-s\ge0$, the contribution of this lift to $W_kH^k(V)$ for a submersive open at $t_\star$ is generated by the class of $L\cap V$, with zero allowed.
\end{thm}

\begin{proof}
\subhead{Necessity}
A simple skyscraper has Euler characteristic one, so by Proposition~\ref{prop:one} it is unique and all orders are nonzero. By Lemma~\ref{lem:pos} and strict support its multiplicity space is a one-dimensional rational Hodge structure of weight $r$. Hence $r$ is even and this structure is $\Q(-r/2)$. Lift it by Lemma~\ref{lem:lift}. For a general torsion character $\chi$ the map
\[
  H^0(T,\delta_{t_\star}(-r/2)\otimes\cL_\chi)
                \longrightarrow H^r(W,F^*\cL_\chi)
\]
is an isomorphism. Indeed apply generic vanishing to the inclusion on zeroth perverse cohomology, to its cokernel and to all perverse cohomology sheaves of $K$. Both sides are lines. On finite covers the map respects Hodge types, so the right side has type $(r/2,r/2)$.

Write $\chi$ as $z\in\Q^s/\Z^s$ with the convention that monodromy at a vector $v$ is $\exp(-2\pi i\pair{v,z})$. Exclude characters giving trivial monodromy at some coordinate divisor. For a block of size $n$ set $\alpha_j=\{\pair{v_j,z}\}$, $a=\sum_j\alpha_j$. The cohomology line of this block has type
\begin{equation}\label{eq:hodgetype}
                      (n-1-a,a-1).
\end{equation}
This is also the Hodge type formula on the Fermat cover \cite[Theorem~I]{Shioda}. We give the calculation to fix the sign of the character.

For $n=3$ the holomorphic dimension is $2-a$. Here is the eigendifferential calculation. In the finite cyclic cover of the punctured line trivializing the system, complete the cover and use the corresponding eigenline in the pushforward of the structure sheaf. At a point with coordinate $u=t^e$, a local generator on the cover is $t^{e\alpha_j}$ in the eigenspace, giving connection residue $\alpha_j$. The line therefore has degree $-\sum_j\alpha_j$, by the residue theorem applied in a meromorphic frame. Holomorphic eigendifferentials are obtained by tensoring this line with $\Omega^1_{\PP^1}(\log\{0,1,\infty\})=\cO(1)$, since $t^{e\alpha_j}du/u$ is holomorphic and generates the corresponding eigensheaf. This gives the formula, as the sum is either one or two. The nontrivial monodromies ensure that completion does not change the eigenspace in $H^1$.

For $n\ge4$ one can use Lemma~\ref{lem:join} with labels in $\Q/\Z$ at the fixed character. The proof uses only the nontriviality of the monodromies and the relations on their products in each group. If two residues have nonzero sum modulo one, split them off by the inverse of \textup{(i)}, introducing their negative sum on the triple and their sum on the remaining block. The two new fractional sums add to $a+1$, as required for \eqref{eq:hodgetype}. If every pair sums to zero modulo one, all the residues are $1/2$ and $n$ is even. Split off a pair by \textup{(ii)}. The Tate twist adds $(1,1)$, and the induction ends at $Q_2$, with type $(0,0)$ for the point.

By K\"unneth the type of the product line now gives
\begin{equation}\label{eq:saw}
       \sum_v\bigl(\{\pair{v,z}\}-1/2\bigr)=0 ,
\end{equation}
where the sum counts multiplicities. It holds almost everywhere on the real compact character torus. In fact the torsion points in the required Zariski open are dense there, since a nonzero Laurent polynomial cannot vanish on a real open set in this torus. Away from the finitely many walls the summands are continuous.

On each unoriented rational line choose a primitive integral vector $w$ and let $N_m^\pm$ count the orders $\pm m w$, $m>0$. At frequency $nw$ with $n>0$ the Fourier coefficient of \eqref{eq:saw} is
\[
             -\frac{1}{2\pi i n}
                     \sum_{m\mid n} m(N_m^+-N_m^-).
\]
Indeed the one-variable sawtooth has coefficient $-1/(2\pi i j)$ at nonzero frequency $j$. Its pullback along $mw$ has frequencies only in $\Z m w$. Induction on $n$ gives $N_n^+=N_n^-$ for every $n$. This proves exact pairing, including the lengths.

\subhead{The cycle}
Form the graph of the given pairing, allowing loops, and choose a spanning tree in every connected component. The unused entries on each tree are paired, so take the pairs as the parts. The construction of \eqref{eq:circuitdiagram} has $Y$ a point and $c=r/2$. In homogeneous coordinates $L$ is the locus where one can choose representatives making the entries in each pair opposite. Indeed, after choosing one scaling per tree, the scalings at the other vertices are fixed by the tree edges. The partition equations give exactly the remaining pair conditions. The value on $L$ is
\[
        t_\star=\lambda\prod_{\{v,-v\}}(-1)^v ,
\]
where $(-1)^v$ denotes evaluation at $-1$ of the indicated cocharacter. This is independent of the choice of signs and of the pairing. The morphism \eqref{eq:gysin} becomes \eqref{eq:delta}. Its nonvanishing on the zeroth perverse cohomology was proved by the general twist argument in the proof of Theorem~\ref{thm:circuits}, which used no dominance up to that point. At $k=d-s=r-2s$ the costalk degree is zero. Restricting \eqref{eq:bm} to $V$ gives the class of $L\cap V$, of codimension $k/2$ if nonempty.
\end{proof}

\begin{cor}\label{cor:equality}
For $W=P^r$ with constant coefficients, under the assumptions of Proposition~\ref{prop:strict} one also has $\cD^k(V)=0$ when $s=d-k$. If the whole fibre is submersive, no punctual contribution from \eqref{eq:plus} occurs at its parameter.
\end{cor}
\begin{proof}
For the second assertion a graph as in Theorem~\ref{thm:point} contains a point with entries $\pair{v_{ij},\xi}$ for a general integral covector $\xi$. The logarithmic differential of $\xi F$ at that point vanishes. Indeed on the $i$-th factor put $a_i=\pair{A_i,\xi}$, $b_i=\pair{B_i,\xi}$. The point has $x_i=a_i/(a_i+b_i)$ and
\[
          \frac{a_i}{x_i}-\frac{b_i}{1-x_i}=0 .
\]
It is therefore a critical point of $F$ on that fibre. In all cases a contribution from \eqref{eq:delta} lies in $\src^k(V)$, by taking the product of $L\cap V$ with the middle linear class on $\PP^k$. Proposition~\ref{prop:strict} supplies all terms in \eqref{eq:source}.
\end{proof}

\begin{rem}\label{rem:width}
In particular for $d=3$ and $s=1$ every smooth projective compactification of a submersive open as above satisfies $B$. Indeed $B$ holds in dimensions at most two. Apply Proposition~\ref{prop:strict} and Corollary~\ref{cor:equality} for $k=1,2$ and use Lemma~\ref{lem:graphs} on the boundary.
\end{rem}

\subsection{Chow groups in the presence of a complete pairing}
The pairing has a second consequence that also controls the boundary. For the use of ratios to make two simplex equations linear see Zheng \cite[Lemma~8.3, (8.1) and Proposition~8.4]{Zheng}. Here each pair gives a column of a matrix indexed by the blocks. Compactify each $Q_{n_i}$ by its projective hyperplane and apply the blow-ups of Lemma~\ref{lem:blow} directly to the rows of \eqref{eq:block}. This gives a smooth projective variety $M$ with a morphism $\bar F:M\to(\PP^1)^s$. The proof of the lemma uses only normal crossings and the monomial expressions, so the block dimensions are unrestricted.

\begin{thm}\label{thm:chow}
Suppose all nonzero vectors in \eqref{eq:block} admit a pairing into opposites. Zero vectors and constant factors are allowed. For every $t\in T$, the fibre $X=\bar F^{-1}(t)$ has surjective exterior product
\begin{equation}\label{eq:CK}
       \CH_*(X)\otimes\CH_*(Y)\longrightarrow\CH_*(X\times Y)
                    \quad\text{for every variety }Y .
\end{equation}
If $X$ is smooth, its Chow motive is a finite direct sum of Tate motives.
\end{thm}
\begin{proof}
We may take the reduction of each fibre since this leaves its Chow groups and those of its products unchanged. We use the Chow--K\"unneth generation property \eqref{eq:CK} for varieties. See Canning and Larson \cite[Definition~3.1 and Lemmas~3.3--3.5]{CL} for a version with stacks. By localization it passes to opens and holds for a finite closed filtration if it holds for the strata. Indeed one closes the cycles from the first factor of the open stratum and subtracts the resulting exterior products. By homotopy invariance it passes to vector bundles. It also descends from $S\times\Gm$ to $S$. Flat pullback to this product is an isomorphism on Chow groups with degree shifted by one, also after product with $Y$. To see this, remove the zero section from $S\times\A^1$, observing that $Z\times\{0\}$ is principal on $Z\times\A^1$ for each integral $Z\subset S$.

Consider a stratum of the original boundary with vanished entries $J$, including $J=\varnothing$ for the interior. Write $I_i$ for the surviving entries in block $i$. There are at least two. Normalize one entry $h_i\in I_i$ to one. The corresponding affine coordinates trivialize all normal lines over this stratum. In the notation of Section~\ref{sec:compact} a cone $\sigma$ above it meets the fibre over $T$ only if $A_J(\sigma)=0$. In that case, with $R_\sigma=1$ in the interior, the stratum of the fibre is
\begin{equation}\label{eq:orbit}
  S=\left\{(z,y)\in\prod_iQ_{|I_i|}\times R_\sigma:
        \lambda\,\theta(y)\prod_i\prod_{h\in I_i}z_h^{v_h}=t\right\}.
\end{equation}
Here $\theta_*:\Z^J/L_\sigma\to\Z^s$ is induced by $A_J$. We have abbreviated the double index of each entry to $h$.

Take $S\times\Gm^b$ by using arbitrary nonzero representatives $Z_h$ in place of $z_h=Z_h/Z_{h_i}$. Retain each pair whose two entries survive. Two kinds of exponents in \eqref{eq:orbit} belong to the integral image of $\theta_*$. These are
\begin{enumerate}
 \item $v_h$ for an unpaired surviving entry, since it is zero or the negative of the order of a vanished entry,
 \item $-\sum_{h\in I_i}v_h$ for the normalization factor $Z_{h_i}$, since this is the sum of the vanished orders of that block.
\end{enumerate}
Choose lifts of these vectors to the cocharacter lattice of $R_\sigma$. Multiplying $y$ by the corresponding monomials absorbs both types of factors. Denote the new variable by $y'$. This change is invertible and works even for a nonsaturated image lattice.

For an intact pair $e$ labelled $v_e,-v_e$ write $Z_{e,+}=-r_e x_e$, $Z_{e,-}=x_e$. Write $Z_h=x_h$ for an unpaired survivor. The equations become
\[
 \theta(y')\prod_e r_e^{v_e}=t\lambda^{-1}\prod_e(-1)^{v_e},
       \qquad A(r)x=0,\qquad x_j\ne0 .
\]
The matrix of the block sums has one column $\mathbf e_{i_-}-r_e\mathbf e_{i_+}$ per pair and a unit column $\mathbf e_i$ for each unpaired survivor in block $i$. This includes a pair in the same block. Up to column scalars this is the incidence matrix of a gain graph with half-edges \cite[\S2, Theorem~2.1\textup{(a)}]{Zas}.

To determine its rank, a left null vector $a$ must satisfy $a_{i_-}=r_ea_{i_+}$ for each pair and $a_i=0$ for a unit column. On each connected component of the graph of intact pairs, transport along a spanning tree expresses $a$ in terms of a single value. This value is free precisely when there is no unit column there and all the remaining edges give consistent ratios. These tests are monomial equations in $r$. Stratify the base $(r,y')$ by their truth values. By the elementary divisor theorem, each stratum is open in a finite disjoint union of translated tori. Such a stratum satisfies \eqref{eq:CK} since each piece is open in an affine space. On it the kernel is a vector bundle and the conditions on $x_j$ define an open. The strata can be taken in a closed filtration by the number of equations satisfied.

This proves \eqref{eq:CK} for $S\times\Gm^b$, hence for $S$ and then for $X$. For smooth projective $X$ take $Y=X$. Expressing the diagonal as a sum of exterior products factors the identity of its Chow motive through a finite sum of Tate motives. Any summand of this sum is itself such a sum, since distinct Tate motives have no morphisms between them and each has endomorphism ring $\Q$. Compare Totaro \cite[Theorem~4.1 and its proof]{Tot}.
\end{proof}
\section{One multiplicative equation and its nodal fibre}\label{sec:scalar}
Consider \eqref{eq:scalarintro}. Beukers, Cohen and Mellit \cite[Theorem~6.1 and the preceding equations]{BCM} count points of the same several-block equations over finite fields when the orders in each block have greatest common divisor one. Their single-block boundary calculation \cite[(5.1)]{BCM} also exhibits the power given by the common divisor of the vanished orders. Gugiatti and Rodriguez Villegas \cite[\S\S1.2--1.3, in particular (11) and (20)--(21)]{GRV} use blocks to compare hypergeometric variations. For a primitive vector associated with an irreducible hypergeometric system of positive rank defined over $\Q$, Abdelraouf and Gugiatti \cite[Theorems~1.1--1.2]{AG} identify this system with the top weight graded piece of primitive compactly supported middle cohomology, assuming nontrivial monodromy at the normalized parameter one on the full compactly supported middle cohomology. They verify this hypothesis for curves and for even-dimensional fibres.

There is a direct overlap with Zheng's preprint \cite[Propositions~14.1 and 21.1]{Zheng}. With the covering exponent in his equation (21.1) equal to one, Proposition~21.1 gives Fermat and Tate sources outside the middle degree, with algebraic Lefschetz inverses, for one primitive block at regular parameters. This includes opposite pairs. His proof already uses the boundary gcd and Fermat covers. A common divisor in a single block can be removed by taking roots of the parameter.

The regular-parameter assertion about $B$ for any number of blocks also follows from the result stated in Zheng's second preprint \cite[(35) and Theorem~11.1]{Zheng2}. Here are the details for the projective model. Write $v=g\gamma$ with $\gamma$ primitive, $g>0$. Resolve $z^\gamma$ on $\prod_i\PP^{n_i-1}$ by the same boundary subdivisions. Each block hyperplane meets every torus orbit transversely or misses it. This remains true after subdivision since the new orbits project smoothly onto the corresponding old ones. Thus the ambient blow-ups restrict to the chosen ones, and any further centres needed to separate signs off the hyperplanes miss their common transform. The latter is cut out by the pulled-back sections.

Over $\Gm$ the ambient morphism defined by $z^\gamma$ is a product by a torus splitting. Each fibre is a smooth projective toric variety with character lattice
\[
       M/\Z\gamma,\qquad M=\bigoplus_i\{a\in\Z^{n_i}:\textstyle\sum a_j=0\}.
\]
In block $i$ the terms have distinct weights $[e_j-e_{h_i}]$ for a fixed index $h_i$, since $\gamma$ has full support. A Cayley relation must sum to zero in every block and vanish in $M/\Z\gamma$. The relation lattice is therefore $\Z\gamma$. Varying all the nonzero coefficients $a$ of the hyperplanes gives, by translation, the primitive parameters $a^\gamma$. These are smooth complete intersections of the expected dimension for general $a$, as verified below. The cited assertion for the square at very general coefficients gives algebraicity of the inverse Lefschetz classes there. The spreading proof of Lemma~\ref{lem:spec} applies unchanged to a very general point, by including the countably many exceptional loci in the field of definition. It gives $B$ at every smooth member, hence on the disjoint union for $u^g=t$ at regular $t$.

For a critical parameter, Schoen \cite[\S3, Theorem~3.5]{Sch} proves the Hodge conjecture for the blow-up at the nodes of the odd-dimensional hypersurface $\sum_{i=1}^n x_i^n=n\prod x_i$. On nonzero coordinates $z_i=x_i^n$, $z_{n+1}=-n\prod x_i$ map it to the critical member with exponents $(1,\ldots,1,-n)$.

The proof below is independent of these preprint results. It computes the lowest weight on the submersive locus, including the criterion for an extra class at the critical value, and uses the same integer $D$ for the interior and the boundary.
\subsection{The compactified fibres}
On one block, the logarithmic differential is $\sum_i v_i\,dz_i/z_i$. Restricted to $\sum dz_i=0$, it vanishes exactly at $[z_i]=[v_i]$. At that point the quadratic form of the logarithmic Hessian is
\[
                    -\sum_i \frac{(\delta z_i)^2}{v_i}.
\]
On the vector hyperplane $\sum_i\delta z_i=0$ its radical is the radial line spanned by $(v_i)$. Thus the Hessian on the projective tangent space is nondegenerate. The logarithmic Hessian of $F$ is the direct sum of the forms on the factors.

At the boundary use \eqref{eq:orbit}. If $J\ne\varnothing$ and $A_J(\sigma)=0$, the list of orders on $J$ has both signs, since $\sigma$ contains a vector strictly positive on $J$. The quotient to $\Z^J/L_\sigma$ does not change the image of the order map. Thus, in suitable torus coordinates, $\theta(y)=y_1^{g_J}$ with
\[
        g_J=\gcd_{h\in J}|v_h|,\qquad g_J\mid D.
\]
In particular the differential on the stratum is surjective. Thus every fibre over $\Gm$ is smooth along the boundary and meets each boundary stratum transversely. Each such intersection has dimension less than $d$, so the open fibre is dense.

Normalize the surviving coordinates as in \eqref{eq:orbit}. Take $D$-th roots of those coordinates on each factor. This gives a finite \'etale surjection from the nonzero-coordinate open of a Fermat hypersurface
\[
            Y_m=\{u_0^D+\cdots+u_{m+1}^D=0\}\subset\PP^{m+1},
             \qquad m=|I_i|-2 .
\]
Here $Y_0$ is a finite set. The monomial in \eqref{eq:orbit} now has a $g_J$-th root, so the fibre stratum is covered by copies of the product of those opens times $(\Gm)^{\dim R_\sigma-1}$. The resulting projective sources are products of Fermat hypersurfaces and projective lines. They satisfy $B$ by weak Lefschetz on smooth hypersurfaces and stability under products.

The fibre at the critical parameter has one ordinary double point in the interior. Its blow-up is smooth with exceptional divisor a smooth projective quadric of dimension $d-1$, by the nondegenerate quadratic tangent cone. In dimension one this gives two points over the node. The quadric has algebraic cohomology, as follows from its affine paving. For instance, one affine chart is an affine space and its complement is a projective cone over the quadric two dimensions lower. Separating off the vertex gives the induction, starting with points and a conic. The same paving gives \eqref{eq:CK} for the quadric. Theorem~\ref{thm:chow} and localization therefore prove the Chow motive statement of Theorem~\ref{thm:scalar} also after the blow-up.

\subsection{The lowest weight on the smooth part}
Write $V_t$ for the whole submersive locus of $F^{-1}(t)$ in $W$. For $\theta\in\Q/\Z$ let $L_\theta$ have monodromy $\exp(2\pi i\theta)$ on $\Gm$. Consider the characters for which, separately in each block, either all or none of the residues $\theta v_{ij}$ vanish in $\Q/\Z$. Let $I(\theta)$ be the set of blocks in which none vanish and put
\[
     k_\theta=\sum_{i\in I(\theta)}(n_i-2),\qquad
     A_\theta=W_{k_\theta}H^{k_\theta}(W,F^*L_\theta^{-1}).
\]
If $k_\theta<d$, some block has all residues zero. Its orders include both signs, so $\operatorname{ord}(\theta)\mid D$.

\begin{prop}\label{prop:characters}
For $0\le k<d$, restriction gives an injection
\begin{equation}\label{eq:characters}
    \bigoplus_{k_\theta=k} A_\theta\otimes(L_\theta)_t
                      \ \hookrightarrow\ W_kH^k(V_t,\C)
\end{equation}
in which each summand on the left is a line. It is an isomorphism except when the orders pair into opposites, $t=F(x_\star)$ and $k=d-1$. In that case a complementary line of type $(k/2,k/2)$ is supplied by the cycle of Theorem~\ref{thm:point}.
\end{prop}
\begin{proof}
Put $M_j=\pv H^jK$. For $k<d$ every constituent of $M_{k-d}$ has Euler characteristic zero by \eqref{eq:one}. On $\Gm$ the structure theorem makes each such constituent a shifted local system. Extensions remain shifted local systems, as is seen by restricting to small disks. Write $M_{k-d}=E_k[1]$ with $E_{-1}=0$ by restriction to the general fibre in ordinary degree $-1$. We write $W_{k+1}M_{k-d}=(W_kE_k)[1]$. The lowest part $W_kE_k$ is semisimple with finite monodromy by Lemma~\ref{lem:finite}.

The perverse Leray spectral sequence has only the columns $-1,0$ by affine vanishing and the dimension of the base. Hence, for any $\theta$,
\[
 0\to H^1(\Gm,E_{k-1}\otimes L_\theta^{-1})
 \to H^k(W,F^*L_\theta^{-1})
 \to H^0(\Gm,E_k\otimes L_\theta^{-1})\to0 .
\]
The left term has weights $\ge k+1$. For the quotient by $W_{k-1}E_{k-1}$ this follows from the direct image bound. For $W_{k-1}E_{k-1}$ pass to a finite power cover trivializing its monodromy and the twist. On that cover evaluation of global sections on a fibre is an isomorphism of Hodge structures, and cup product with $H^1(\Gm)=\Q(-1)$ gives all its first cohomology. Trace gives the bound downstairs. For the right term the weight $k$ part is the invariant space of $W_kE_k\otimes L_\theta^{-1}$, by the lower bound on the quotient. Thus the weight $k$ of the middle term is the multiplicity space of $L_\theta$ in $W_kE_k$.

On a block with trivial coefficient only $H^0$ contributes at the lowest weight, by Lemma~\ref{lem:hattori}. If some but not all residues vanish, restore a coordinate divisor of trivial monodromy. The resulting torus has zero twisted cohomology. The term following $H^j$ of the open in the Gysin sequence is in degree $j-1$ with twist $(-1)$, hence has weights $\ge j+1$. The remaining case gives the single pure line of Lemma~\ref{lem:hattori}. K\"unneth proves the claimed list of multiplicity spaces.

Set $j=k-d$, $\ell=j+1$. The two possible costalk degrees $0,1$ give
\[
  0\to(E_k)_t(-1)\to H^\ell(i_t^!K)\to H^0(i_t^!M_{j+1})\to0.
\]
For $j+1<0$ the last term vanishes. For $j+1=0$ it detects a punctual subobject of $M_0$. Theorem~\ref{thm:point} applies since the unique positive constituent occurs in $P_0$. In the paired case the representatives $z_{ij}=v_{ij}$ lie on the incidence variety, so $t_\star=F(x_\star)$. The lift \eqref{eq:delta} splits off the corresponding line on the costalk. As $2d-k\ge2$, removing at most one point preserves $H^{\BM}_{2d-k}$ by localization. Equation~\eqref{eq:bm}, followed by the twist $(1)$, therefore identifies the middle term with $H^k(V_t)$. Take weight $k$ after this twist.

For the description by restriction put $p:\Gm\to\pt$ and $N=K\otimes L_\theta^{-1}$. The source of the counit $p^*Rp_*N\to N$ satisfies
\[
     \pv H^j(p^*Rp_*N)=p^*H^{j-1}(\Gm,N)[1].
\]
By naturality for $\pv\tau_{\le j}N$ and its projection to $\pv H^j(N)[-j]$, the map in perverse degree $j$ is the edge map to the invariant space above followed by evaluation. On the point costalk the source has only the degree-one column of shifted local systems. The map thus lands in $(E_k)_t(-1)\otimes(L_\theta^{-1})_t$. On $V_t$ it cups with the pulled-back orientation class of $t$ and then uses the Thom isomorphism, which is ordinary restriction. This proves \eqref{eq:characters}.
\end{proof}

\begin{cor}\label{cor:node}
Let $T_\star$ be monodromy about $F(x_\star)$ on the middle cohomology of the smooth open fibres of \eqref{eq:scalarintro}, with or without compact supports. Then
\[
 \operatorname{rank}(T_\star-1)=
 \begin{cases}
 0&\text{if the orders pair into opposites},\\
 1&\text{otherwise}.
 \end{cases}
\]
The first case is precisely the one in which the smooth part of the critical fibre acquires the extra line of Proposition~\ref{prop:characters} in degree $d-1$.
\end{cor}
\begin{proof}
Put $p=F(x_\star)$, $U=\Gm\setminus\{p\}$ and $M=\pv H^0K$. By the boundary calculation the compactified family and all its boundary intersections are smooth over $U$. Hence $M|_U=(R^dF_*\Q)|_U[1]$. By \eqref{eq:LMW} all constituents of $M$ other than $P_\star$ are shifted local systems on $\Gm$. In the paired case, Theorem~\ref{thm:point} embeds the skyscraper $P_\star$ into $M$. The quotient is a shifted local system on $\Gm$ with the same restriction to $U$, so $T_\star=1$.

Otherwise $M$ has no punctual constituent, so $H^0(i_p^*M)=H^0(i_p^!M)=0$. Write $E=(R^d F_*\Q)|_U$ and $j:U\hookrightarrow\Gm$. Localization identifies $H^{-1}(i_p^*M)$ with $H^{-1}(i_p^*Rj_*E[1])=\ker(T_\star-1)$. Since $\chit(U)=-1$, additivity gives
\[
     1=\chit(\Gm,M)=\operatorname{rank}E-\dim\ker(T_\star-1).
\]
Duality gives the same ranks for compact supports.
\end{proof}

For the one-block data in \cite[(2)--(4) and Theorem~1.1]{AG}, the ratio in (2) is nonconstant and hence the orders cannot pair. Dividing the parameter by $F(x_\star)$ puts the singular value at one, so the corollary verifies the monodromy hypothesis in every positive fibre dimension. For a primitive list without opposite pairs, Zheng \cite[p.~37, before Theorem~17.1]{Zheng} also obtains nontrivial monodromy by an ordered product of curves.

\subsection{Correspondences from a single Fermat curve}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:scalar}]
The characters in \eqref{eq:characters} occur on the finite \'etale cover
\[
                  \widehat W=\{(z,s):s^D=F(z)\}.
\]
Let $U$ be the product of the nonzero-coordinate opens of the Fermat hypersurfaces $Y_{n_i-2}$. The disjoint union of $D$ copies of $U$ maps onto $\widehat W$ by
\[
           y\longmapsto \left(y^D,\ \zeta\prod_{i,j}y_{ij}^{v_{ij}}\right),
                         \qquad \zeta^D=1 .
\]
This is the pullback to $\widehat W$ of the simultaneous root cover of $W$, hence finite \'etale and surjective. For fixed $t$, choose $s$ above $t$ and restrict to the section over $V_t$. Pullback and trace over all sheets express the restrictions in \eqref{eq:characters} by graph correspondences from the projective product, since that product supplies the lowest weight of $U$. The additional line, when present, is algebraic. Lemma~\ref{lem:graphs} with the boundary and exceptional quadric described above proves $B(X_t)$.

Every $Y_m$ is supplied by powers of $C_D$ and Tate twists. We recall the construction of Shioda and Katsura \cite[Lemmas~1.1--1.2]{SK}. For $m\ge2$ and $\eta^D=-1$, the map
\[
  C_D\times Y_{m-1}\dashrightarrow Y_m,\qquad
  (x,y)\longmapsto[x_0y_m:x_1y_m:\eta x_2y_0:\cdots:\eta x_2y_{m-1}]
\]
has base ideal $(x_2,y_m)$ at its zeros. Blowing up $Y_0\times Y_{m-2}$ resolves the map. It is generically finite and onto, as one sees by fixing the sum of the first two output powers at $-1$ on a dense open. In degree $q$ the exceptional term in the blow-up formula is $H^{q-2}(Y_0\times Y_{m-2})(-1)$. The algebraic maps of that formula, pullback and trace give the assertion by induction.

The K\"unneth projectors for curves now give a surjection from a direct sum as in the theorem for $k<d$. Let $\pi$ be the direct sum of the exterior products of the projectors onto $H^1(C_D)$ on the relevant powers of $C_D$, using a point for the zeroth power. Extend the surjection $u$ to the full source groups by precomposing with $\pi$, so $u\pi=u$. With $P=\bigoplus_iP_i$ and $R=uP\,{}^tu$ as in Lemma~\ref{lem:gram},
\[
        \pi P\,{}^tu\,R^{-1},\qquad
        R^{-1}=L^{d-k}(R L^{d-k})^{-1},
\]
gives an algebraic right inverse on $H^k(X_t)$, by the same polynomial argument. For $k>d$ use hard Lefschetz and $B(X_t)$, adding $k-d$ to the twist index $a'$ obtained in degree $2d-k$. This proves the theorem.
\end{proof}

\begin{cor}\label{cor:mon}
On $\Gm\setminus\{F(x_\star)\}$ the variations $H^k(X_t)$ for $k\ne d$ become constant after the cover $t=u^D$. For every $D\ge3$ there are two blocks for which this exponent is necessary.
\end{cor}
\begin{proof}
Use $s=u$ in the preceding construction. Each boundary cover is also defined over this base by taking $u^{D/g_J}$ for the required root of $t$. Thus all the graph correspondences are defined relatively over this cover, with constant projective sources. Close them in the products of the projective families. At a general parameter the restrictions are the required graph closures, by generic flatness and the smaller dimension of the complements in the closures. Their classes give maps of variations on the smooth base. A surjection on one fibre gives a surjection everywhere, and a quotient variation of a constant one is constant by strictness. For the upper degrees use relative hard Lefschetz.

For sharpness take $Q_3\times Q_4$ with lists $(1,1,-2)$ and $D(1,1,1,-3)$. The exponent in Theorem~\ref{thm:scalar} is exactly $D$. The character $1/D$ occurs in \eqref{eq:characters} for $k=1$. The evaluation maps in its proof identify this summand as a local system on the regular base, and restriction identifies $H^1(X_t)$ with $W_1H^1(V_t)$ by localization in codimension one. Thus the monodromy has order $D$.
\end{proof}
\section{A torus quotient of a single hyperplane complement}\label{sec:hyperplane}
Let $p:\mathbb T_N\to T$ be any surjective homomorphism of tori with connected kernel. Write $F=p|_{Q_N}$, $r=N-2$, $s=\dim T\ge1$, $d=r-s>0$, and assume $F$ dominant. For $v_i$ the image of the $i$-th coordinate cocharacter, $\sum_i v_i=0$. Use constant coefficients.

\begin{thm}\label{thm:oneblock}
With $K=RF_*\Q_{Q_N}[r]$ and $P_b$ as in \eqref{eq:low}, one has
\begin{equation}\label{eq:oneblock}
  P_{-d}=\Q_T[s],\qquad P_b=0\quad(b\notin\{-d,0\}).
\end{equation}
If every $v_i$ is nonzero, $P_0$ is simple over $\C$, pure of weight $r$ and of Euler characteristic one. Otherwise $P_0=0$. For $0<k<d$ and any open $V$ of the submersive locus of any fibre the map \eqref{eq:singleintro} is surjective with $\cP=P_0$.
\end{thm}
\begin{proof}
Meridians about the coordinate hyperplanes on the projective completion of $Q_N$ generate the cocharacter lattice of $\mathbb T_N$, with the diagonal relation. Since $p$ has connected kernel, $F$ induces a surjection on fundamental groups. Every nontrivial character of $T$ therefore gives a nontrivial coefficient on $Q_N$. By Lemma~\ref{lem:hattori} and generic vanishing, \eqref{eq:one} holds. The same clean-extension argument as in Proposition~\ref{prop:one} puts the unique positive constituent in $P_0$ if all $v_i$ are nonzero.

If $v_i=0$, restore the $i$-th coordinate hyperplane. This gives a torus of dimension $r$ on which the map extends to a translated homomorphism, since the $i$-th entry does not occur in any target character. It is dominant, so the generic twisted cohomology of the larger open vanishes. The direct image from that open supplies all the lowest weights, by the cone argument of Lemma~\ref{lem:lift}. Thus the positive constituent does not occur in the lowest weights in this case.

Suppose now that a simple summand of $P_b$ has Euler characteristic zero. By Lemma~\ref{lem:adj},
\[
     H^{r+b-h}\bigl(Q_N,F^*(\cL_\rho^{-1}\otimes q^*\cL_\chi)\bigr)
                      \ne0\quad(\chi\text{ general on }T/S).
\]
Since $F$ is affine, $b\le0$ and hence $r+b-h<r$. Lemma~\ref{lem:hattori} implies that $\rho^{-1}q^*\chi$ is trivial for general $\chi$. Therefore $S=T$ and $\rho=1$. The summand is constant.

To test the multiplicity of the constant object, use $u_b$ to obtain
\begin{equation}\label{eq:constant}
          H^{-s}(T,P_b)\longrightarrow H^{d+b}(Q_N).
\end{equation}
It is injective. Over $\C$, the source is $\Hom(\C_T[s],P_b)$ in the perverse category. A nonzero morphism remains nonzero after composing with $u_b[b]$, since the latter is injective in zeroth perverse cohomology. The composite represents exactly the image in \eqref{eq:constant}. Evaluation $H^{-s}(T,P_b)\to H^{-s}(i_x^*P_b)$ at a general $x$ is injective too. Indeed a nonzero map from the simple constant sheaf gives a nonzero inclusion of local systems on a common dense open.

The stalk group has weights $\le r+b-s=d+b$ by the bound for $i_x^*$. The right side of \eqref{eq:constant} vanishes for $d+b<0$ and is pure of weight $2(d+b)$ otherwise. Strictness proves that $d+b=0$ is necessary, and the multiplicity is at most one. The unit $\Q_T\to RF_*\Q_{Q_N}$ is nonzero in ordinary degree zero on a dense open, so it supplies this copy in the lowest weight of perverse degree $-d$. This proves the claims about the $P_b$.

Finally $i_t^!\Q_T[s]$ has cohomology only in degree $s$. The term with $b=-d$ in \eqref{eq:costspan} can therefore contribute only for $\ell+d=s$, that is, $k=0$. For positive $k$ only $P_0$ remains, and \eqref{eq:costspan} followed by \eqref{eq:bottom} proves the asserted surjection. This map is independent of the lift. Indeed $K\in\pv D^{\le0}$ and two lifts differ by a map through $\pv\tau_{<0}K$. The same filtration argument gives zero in the required costalk weight for that truncation.
\end{proof}

\subsection{Hypersurfaces and an arbitrary birational class}
\begin{proof}[Proof of Theorem~\ref{thm:C}]
For the stated exponents the differences $u_i-u_j$ generate $\Z^{d+1}$, since the support includes $0$ and the unit vectors. Thus $x\mapsto[x^{u_i}]$ embeds $\Gm^{d+1}$ as a subtorus. On rational cocharacter spaces the kernel of $\Q^N\to \pi_1(T)\otimes\Q$ is precisely the vectors
\[
               (\lambda(u_1),\ldots,\lambda(u_N)),\qquad
                    \lambda\text{ affine-linear over }\Q .
\]
No nonconstant affine-linear function takes only the values zero and one on this support, by testing $0,e_i,2e_i$ for each $i$. In particular no $v_i$ is zero. The same argument shows that no proper nonempty subcollection of the $v_i$ has sum zero.

For any $c=[c_1:\ldots:c_N]\in\mathbb T_N$, the fibre over $p(c)$ is the Laurent hypersurface
\begin{equation}\label{eq:laurent}
                \sum_{j=1}^N c_j x^{u_j}=0
                      \qquad(x\in\Gm^{d+1}).
\end{equation}
This follows by parametrizing the coset by $[c_j x^{u_j}]$. The map is dominant, since a general degree-$m$ projective hypersurface is smooth and meets the torus in a nonempty open. Smooth points of the hypersurface scheme \eqref{eq:laurent} are exactly the points of the fibre where $F$ is submersive, by transversality to the coset. Theorem~\ref{thm:oneblock} gives the first assertions. For general $t$ and $0<k<d$, \eqref{eq:genericweight} gives zero lowest weight since $P_{k-d}=0$. The same holds on smaller opens by restriction.

For any smooth irreducible projective $d$-fold $X$, a transcendence basis and a primitive element for its function field give a birational model as an irreducible affine hypersurface in $\A^{d+1}$. We can require its degree to be at least three. In an equation depending on $x_1$ replace $x_1$ by $x_1+x_2^a$ for $a$ larger than the original degree and at least three. The highest power of $x_1$ in the original equation produces a term of strictly larger $x_2$-degree than all lower powers. Homogenize to a polynomial $f$ of degree $m\ge2$. A general linear change of projective coordinates makes every degree-$m$ coefficient nonzero. For each coefficient the polynomial in the entries of the substitution matrix is nonzero, as seen by testing the singular substitution $x\mapsto v\,l(x)$ with $f(v)\ne0$ and all coefficients of the linear form $l$ nonzero. Intersect the resulting finitely many dense opens with the invertible matrices. After dehomogenizing we have a model \eqref{eq:laurent}. There are isomorphic dense opens in its submersive locus and in $X$.

The assertion about cycles in the theorem is exactly $\cD^k(V)=0$, since \eqref{eq:singleintro} is onto. The two implications follow from Proposition~\ref{prop:criterion}, using $B$ for curves to start. This proves the theorem.
\end{proof}
\subsection{Partitions after passage to three-punctured lines}
For a block $Q_n$ remove the loci where a proper nonempty initial sum of the coordinates vanishes. On $z_1=-1$ this identifies the resulting open with $P^{n-2}$ by
\begin{equation}\label{eq:chain}
       x_i=\frac{z_{i+1}}{z_{i+1}+\dots+z_n},\qquad
       z_{i+1}=x_i\prod_{h<i}(1-x_h),\qquad
       z_n=\prod_{h=1}^{n-2}(1-x_h)
\end{equation}
for $1\le i\le n-2$. The three order vectors at the $i$-th factor are
\[
              v_{i+1},\qquad \sum_{j=i+2}^n v_j,\qquad
                                    \sum_{j=1}^i v_j .
\]

This reduction can be written entirely on powers of the three-punctured line. Use \eqref{eq:chain} on $Q_N$ in any ordering of the monomials. All the resulting order vectors are nonzero by the affine-linear test above. No proper nonempty subsum of \eqref{eq:laurent} vanishes identically on the chosen irreducible hypersurface. Otherwise its polynomial, of degree at most $m$, would be a scalar multiple of the defining polynomial. Hence the chain open meets that member densely. Restriction to the chain open gives surjections on the lowest perverse weights by the cone argument of Lemma~\ref{lem:lift}. By Proposition~\ref{prop:one} and Theorem~\ref{thm:oneblock}, the unique positive constituent on this power of $P$ is again $\cP$.

Under the hypotheses of Theorem~\ref{thm:oneblock} with every $v_i\ne0$, a proper nonempty zero-sum subset gives $c\ge1$. For $0<k<d$, Theorems~\ref{thm:oneblock} and~\ref{thm:circuits} and Proposition~\ref{prop:criterion} then give $\cD^k(V)=0$ under $B$ in dimensions below $d$. The affine-linear test excludes such a subset here. For $m\ge3$ this obstruction persists after the passage to $P^{N-2}$.

\begin{prop}\label{prop:trees}
Take the complete monomial support of Theorem~\ref{thm:C} with $m\ge3$. Split the list into smaller blocks by any sequence of inverses to Lemma~\ref{lem:join}\textup{(i)}, thus introducing pairs of opposite orders at the cuts. Every construction of Theorem~\ref{thm:circuits} on the resulting blocks has $c=0$.
\end{prop}
\begin{proof}
The cuts give a tree with the original entries as leaves and at least three incident edges at every internal vertex. Each half-edge at an internal vertex is labelled by the sum of $v_i$ over the leaves on the far side. This follows by induction, since every vertex has total order zero.

If two labels are opposite, the sum of the indicator vectors of their leaf sets belongs to the cocharacter kernel computed above. It is the evaluation of an affine-linear function taking only the values $0,1,2$. Testing $0,e_j,2e_j,3e_j$ for all $j$ forces constancy. Both sets are nonempty and proper, so they are complementary. In a tree without bivalent vertices, distinct edges yield distinct splits of the leaves. Indeed a branch between two edges contains a leaf, and there are leaves on the two outside branches as well. Thus opposite labels can only be the two sides of the same internal edge.

Merging a forest now simply contracts some of these edges. At each new vertex the leaf sets on the remaining branches partition all the leaves. A nonempty proper union would violate the affine-linear test for an indicator. Hence $g_B=1$ at every tree.
\end{proof}

\begin{prop}\label{prop:sparse}
The Lefschetz standard conjecture over $\C$ is equivalent to the following assertion. For every system \eqref{eq:product} with at most three occurrences of variables or their complements per equation, counting multiplicities and allowing inversion, every nonempty smooth fibre $V$ of dimension $d=r-s$ satisfies $\cD^k(V)=0$ for $0<k<d$.
\end{prop}
\begin{proof}
We describe a different presentation, allowing auxiliary variables. Use the irreducible affine model $f=0$ in the proof of Theorem~\ref{thm:C}. Choose a polynomial $b$ nonzero modulo $f$ so that on $b\ne0$ the hypersurface is smooth and identified with an open in the given variety. Such a principal open exists inside the domain of any birational identification.

Represent each input and intermediate value by a variable in $P$ times a nonzero constant, choosing the constants so as to retain a dense open of $f=0$. Products $w=uv$ require one new variable and one equation. For a sum $w=u+v$ introduce the value $w$ and the unscaled ratio $a$ by
\[
                  aw=u,\qquad (1-a)w=v .
\]
These equations eliminate $w,a$ uniquely as functions when $u,v,u+v$ are nonzero. Constants are absorbed into the parameters. Form all monomials of $f$ and all partial sums except the last, then equate the penultimate sum to the negative of the last monomial. All stored functions are generically nonzero by irreducibility and the degree argument above. For $b$, first remove any nonempty subsum vanishing identically on $f=0$, repeating until none remains. Compute the resulting polynomial in the same manner, now including its final value if nonconstant. This enforces $b\ne0$ on the hypersurface.

By elimination the whole fibre is the graph over a dense open of the chosen smooth hypersurface locus, scheme-theoretically. The number of equations is one more than the number of auxiliary variables. Thus $r-s=d$ and the tangent dimension shows that the differential is everywhere surjective on this fibre. In particular the map is dominant. Apply Proposition~\ref{prop:criterion} in both directions.
\end{proof}
\subsection{The kernel in the hypersurface family}
The passage from a projective incidence correspondence to one nonconstant simple perverse sheaf is classical. In the projective Radon transform, Brylinski \cite[Th\'eor\`eme~3.1 and Corollaire~3.3]{Brylinski} proves the equivalence modulo constants that accounts for this phenomenon. For a Laurent family on the affine coefficient space, Reichelt \cite[Propositions~2.7--2.8 in the arXiv version]{Rei} gives the Radon description and computes the constant terms outside degree zero. Here we have first divided the coefficient torus by diagonal changes of variables.

For projective hyperplane sections of a smooth even-dimensional variety, Brosnan, Fang, Nie and Pearlstein \cite[Theorems~5.1 and 5.11 in the authors' version]{BFNP} treat perverse weak Lefschetz and the possible divisorial term. For the Betti number defects when the middle variation is nonconstant, see Brosnan \cite[Theorems~1.7 and 3.1 and (3.2) in the author's version]{Brosnan}. Under the hypothesis of nontrivial vanishing cohomology, Schnell \cite[Theorem~C, Lemma~9 and (28)]{Res} obtains full support and a formula for the cohomology of every projective member. Dualizing that formula gives the projective groups relevant here. We give a direct comparison with the open family, including the kernel on restriction to $V$. The proof also applies when the vanishing cohomology is zero.

Fix $t$ as in Theorem~\ref{thm:C}. Let $Z\subset\PP^{d+1}$ be the corresponding projective hypersurface, $D_V=Z\setminus V$, $q=2d-k$ and
\[
  C_k=H^\ell(i_t^!\cP)(s),\qquad
  A_k=\im\!\left(H^k(\PP^{d+1})\xrightarrow{\,u\mapsto u|_Z\cap[Z]\,}
                      H_q(Z)(-d)\right).
\]
Homology uses the reduced space and $[Z]$ uses the scheme multiplicities.

\begin{prop}\label{prop:kernel}
For $0<k<d$ there is an exact sequence of mixed Hodge structures
\begin{equation}\label{eq:kernel}
 0\longrightarrow H^k(\PP^{d+1})\longrightarrow H_q(Z)(-d)
                   \longrightarrow C_k\longrightarrow0
\end{equation}
with first image $A_k$. On $\Gr^W_k C_k$ the kernel of \eqref{eq:singleintro} is
\begin{equation}\label{eq:divkernel}
   \im\!\left(W_{-q}H_q(D_V)(-d)\longrightarrow W_{-q}H_q(Z)(-d)\right)/A_k.
\end{equation}
\end{prop}
\begin{proof}
Choose the section of $p$ obtained by normalizing the constant and linear coefficients to one. Homogenize \eqref{eq:laurent} to obtain
\[
       \pi:\cX\subset T\times\PP^{d+1}\longrightarrow T,\qquad
                      L=R\pi_*\Q_{\cX}[r] .
\]
Its open part in the coordinate torus is $Q_N$ over $T$. For a subset $J$ of $j$ projective coordinates let $\cX_J$ be their common zero locus in $\cX$. If nonempty it is smooth of dimension $r-j$. Indeed after smooth pullback by $p$ and a diagonal change of variables this is the incidence variety over the coefficient torus, an open of a projective bundle over the corresponding coordinate subspace. Coordinate points are avoided because all pure powers have nonzero coefficients.

Let $L_{J,B}$ be the ordinary derived direct image to $T$ from $\cX_J$ with coordinate hyperplanes in $B$ removed, shifted by $r-j$, where $B\cap J=\varnothing$. Use zero for an empty source. By relative weak Lefschetz \cite[Proposition~2.6.1]{dCM}, for $a<0$ and $0\le j\le d$ one has
\[
       \pv H^a L_{J,\varnothing}=
        H^{d-j+a}(\PP^{d+1-j})\otimes\Q_T[s].
\]

Indeed, the complement in $T\times\PP^{d+1-j}$ is affine over $T$. Apply the cited result in degree $a-1$ to the ambient constant sheaf shifted by $r-j+1$. The map giving the displayed isomorphism is restriction from the ambient projective space. Positive perverse degrees are constant as well by Verdier duality for the proper direct image.

For $i\notin J\cup B$, purity gives a triangle
\[
 L_{J\cup\{i\},B}(-1)[-1]\longrightarrow L_{J,B}
                    \longrightarrow L_{J,B\cup\{i\}}\longrightarrow .
\]
It follows by induction on $|B|$ that in negative perverse degrees all constituents are constant. In degree zero the kernel of each deletion map is a quotient of $\pv H^{-1}L_{J\cup\{i\},B}(-1)$. Thus the kernel of $\pv H^0L\to\pv H^0K$ has only constant constituents. Its image is $\cP$ by Lemma~\ref{lem:lift}. The pure source is semisimple, so this surjection splits. In particular it gives
\[
  H^\ell(i_t^!\pv H^0L)\simeq H^\ell(i_t^!\cP)\qquad(\ell<s).
\]

By projective decomposition the projection $L\to\pv\tau_{\ge0}L$ is surjective on costalk cohomology, with kernel supplied by $\pv\tau_{<0}L$. The natural map from $\pv H^0L$ to $\pv\tau_{\ge0}L$ is an isomorphism on the costalk group in degree $\ell$, since all positive perverse degrees are constant. Of the negative degrees only $a=\ell-s=k-d$ contributes. Thus \eqref{eq:bm} for $\pi$, after the twist $(s)$, gives \eqref{eq:kernel}.

By naturality for ambient restriction the first map of \eqref{eq:kernel} cups the ambient class with the pullback of the orientation of $t$. It therefore caps with the fundamental cycle of $Z$. At a general point of each component the multiplicity is the degree on a transverse disk. In the chosen section some $X_i$ with $i>0$ is nonzero at the point, since $[1:0:\cdots:0]$ is excluded. As $m\ge2$, the coefficient of $X_i^m$ is a free base coordinate and the equation can be solved for it. With the other base coordinates fixed, the difference of that coordinate from its value at $t$ is a unit times the local equation of $Z$, giving exactly the scheme multiplicity. For even $k$ the ambient generator pairs with the complementary hyperplane power to give $m$.

The map $L\to K$ on costalks is Borel--Moore restriction. A splitting of the pure quotient onto $\cP$ followed by a projective decomposition gives a lift through $L$, hence the map of Theorem~\ref{thm:C} on the lowest weight. The hyperplane class restricts to zero on $V$, so $A_k$ lies in the kernel of restriction for $k>0$. Localization and strictness now give \eqref{eq:divkernel}.
\end{proof}

If $V$ is dense in $Z$, the kernel vanishes for $k=1<d$. For $k=2<d$ and $V$ dense it is spanned by the images of the divisorial components of $D_V$ modulo the ambient line. Both statements follow from the dimension bound for homology and the fundamental classes in top degree.

\begin{ex}\label{ex:cubic}
Let $S\subset\PP^3$ be the smooth Fermat cubic $x^3+y^3+z^3+w^3=0$. In coordinates $X_0,\ldots,X_4$ put
\[
 B=X_2+X_3,\quad C=X_1+X_2,\quad D=X_3+X_4,\quad
 A=X_0+B+2C+2D.
\]
The cubic $Z$ defined by $A^3-B^3-C^3-D^3=0$ has every coefficient positive, since $A-(B+C+D)=X_0+C+D$ has that property. The invertible change $(x,y,z,w,u)=(-A,B,C,D,X_4)$ identifies $Z$ with the cone over $S$. The vertex $v=[0:1:-1:1:-1]$ belongs to just the coordinate hyperplane $X_0=0$. Thus the entire torus fibre $V$ is smooth.

Projection realizes $Z\setminus\{v\}$ as the total space of $\cO_S(1)$. For $k=2$ it identifies $H_4(Z)(-3)$ with $H^2(S)$ by localization and smooth duality. Away from $v$, the section $Z\cap\{X_0=0\}$ is the inverse image of the plane section $x+y+2(z+w)=0$. In coordinates $a=z+w$, $b=x-y$, $c=z-w$ on this plane, four times the Fermat equation is $a(-7a^2-6b^2+3c^2)=0$. The plane section is a line $L$ and a smooth conic. The remaining four coordinate sections avoid the vertex and give graphs over $S$, each with hyperplane class $h$. The map in \eqref{eq:singleintro} is therefore
\[
        H^2(S)/\Q h\longrightarrow H^2(S)/\langle h,[L]\rangle .
\]
Here $h^2=3$, $h\cdot L=1$ and $L^2=-1$ by adjunction. Also $b_2(S)=7$, since weak Lefschetz gives $b_1=0$ and $c_2(TS)=3h^2$. The displayed dimensions are six and five.
\end{ex}
\subsection{The image of ordinary restriction}
In the family of Theorem~\ref{thm:C} there is an exact calculation of the image from the ordinary stalk. Denote by $z_0$ the entry for the constant monomial and by $z_{e_i}$ the entry for $x_i$. Put
\[
       \alpha_i=(z_{e_i}/z_0)^*\eta\in H^1(Q_N),
       \qquad 1\le i\le d+1 ,
\]
where $\eta$ is a generator of $H^1(\Gm,\Q)$. Let $E^k$ denote the span in $H^k(Q_N)$ of all degree-$k$ products of the $\alpha_i$.

\begin{prop}\label{prop:stalk}
For every $t$ and every $V$ as in Theorem~\ref{thm:C}, the ordinary restriction map satisfies
\begin{equation}\label{eq:ordinary}
 \im\!\left[H^k(i_t^*RF_*\Q_{Q_N})\longrightarrow H^k(V)\right]
                 = E^k|_V,\qquad 0<k<d.
\end{equation}
Its intersection with $W_kH^k(V)$ is zero. For a morphism from a smooth connected pointed algebraic curve $(C,c)\to(T,t)$ meeting the open of smooth projective members transverse to every coordinate stratum, the same equality holds with the source replaced by $H^k(i_c^* R(F_C)_*\Q)$, where $F_C:Q_N\times_T C\to C$ is the base change.
\end{prop}

\begin{proof}
For a general parameter the projective hypersurface $H\subset\PP^{d+1}$ is smooth and transverse to every coordinate stratum. If $U$ is the complement of any subcollection of the coordinate hyperplanes, then
\[
              H^k(U)\longrightarrow H^k(H\cap U)
\]
is an isomorphism for $k<d$ and injective for $k=d$. This follows from weak Lefschetz by successively deleting the hyperplanes. In detail, when deleting a hyperplane $D$ from $U$, compare the two Gysin sequences using the transverse inclusion of $H\cap U$. The terms immediately before and after the new open group in degree $k$ are the degree-$k$ group on the preceding open and the degree-$(k-1)$ group on $D\cap U$ with twist $(-1)$. Apply induction on the number of deletions to both ambient spaces, with dimension one lower on the hyperplane. The five consecutive terms give the isomorphism for $k<d$, using injectivity in degree $k+1$ on the preceding open. For $k=d$, injectivity follows from injectivity on the preceding open and in degree $d-1$ on the hyperplane together with surjectivity in degree $d-2$ on the hyperplane. When $d=0$ only injectivity in degree zero is needed and it holds for a nonempty transverse zero-dimensional section.

Taking all hyperplanes gives the ambient torus $\Gm^{d+1}$. Its degree-$k$ group is spanned by products of the coordinate classes. On \eqref{eq:laurent} the functions $z_{e_i}/z_0$ equal $x_i$ times constants, so $E^k$ maps onto the degree-$k$ cohomology of the general fibre. The transversality conditions are invariant under changes of coefficient representative by the kernel torus. They hold on a nonempty open of $T$.

Represent an ordinary stalk class by a class over the inverse image of a small analytic neighbourhood of $t$. Choose finitely many compact singular cycles spanning $H_k(V,\Q)$. Since $F$ is submersive near their union, all these cycles can be moved simultaneously to a single sufficiently close general fibre by lifting a short path in the base. Explicitly take smooth horizontal lifts of the coordinate vector fields near the compact union and use their flows for sufficiently small times. The trace chains give homologies in the inverse image of the neighbourhood. On the chosen nearby fibre the class agrees with the restriction of some $\alpha\in E^k$. Evaluating the difference on the transported cycles gives zero, and the same is therefore true on all the original cycles. This proves containment in $E^k|_V$. The reverse inclusion follows from the classes defined on $Q_N$.

The products of the $\alpha_i$ are pure of weight $2k$. By strictness their image is pure of that weight, and $2k>k$. The argument with compact cycles works verbatim on a curve after base change, since smoothness along $V$ is preserved and there are arbitrarily close good parameters.
\end{proof}

Thus for $0<k<d$ the only class in $W_kH^k(V)$ extending over an analytic neighbourhood of $t$ is zero. By Proposition~\ref{prop:kernel} the group that remains to be generated is the weight $-q$ part of $H_q(Z)$ modulo the image from $Z\setminus V$, with the indicated twist. To obtain $B$ in general one must still supply the images in this quotient by algebraic correspondences from varieties of dimension $k$.

\section*{Disclosure of AI use}
This manuscript was generated primarily by artificial intelligence and has not undergone human review.

\bibliographystyle{amsplain}
\bibliography{Lefschetz}
\end{document}